\documentclass[EJP,preprint,NODS,nobera]{ejpecp}
\usepackage{booktabs,xcolor}
\hypersetup{colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue!50!black}
\makeatletter
\let\@EJPLOGO\@empty
\makeatother
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\1}{\mathbf 1}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\PP}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cD}{\mathcal D}
\newcommand{\cH}{\mathcal H}
\newcommand{\cK}{\mathcal K}
\newcommand{\dd}{\,d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\wt}{\widetilde}

\newcommand{\lead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}

\allowdisplaybreaks[2]
\TITLE{Sharp endpoint moment conditions for the central limit theorem under logarithmic \texorpdfstring{$\rho$}{rho}-mixing}
\SHORTTITLE{Endpoint moment conditions under logarithmic $\rho$-mixing}
\AUTHORS{Sen Zhang\thanks{Department of Public Basic Courses, Nanjing University of Industry Technology, China.\newline
\href{mailto:szhang@niit.edu.cn}{\texttt{szhang@niit.edu.cn}}.
\href{https://orcid.org/0009-0009-4331-3465}{ORCID 0009-0009-4331-3465}.}}
\DEDICATORY{Preprint}
\AMSSUBJ{60F05}
\AMSSUBJSECONDARY{60G10, 60G55}
\ABSTRACT{We determine when a critical multiplier for the central limit theorem under maximal correlation mixing belongs to the set of multipliers permitting failure. For $\rho(k)\le a[\log(e+k)]^{-\beta}$ with $1/3<\beta\le1$, the answer for any finite nondecreasing weight of at most polynomial growth is a lower-limit comparison with an explicit weight. For $0<\beta\le1/2$ we also determine the exact second-order coefficient in a two-term family. Equality is sufficient for $\beta>1/3$ and admits counterexamples for $\beta\le1/3$. At $\beta=1$ the weight $(\log x)^{3a/\pi}$ suffices at equality. The counterexamples are reversible and have no nondegenerate full-sequence limit under any deterministic affine normalization. Their construction combines a renewal cluster with delayed compensation and a Gaussian process.}
\begin{document}
\hypersetup{pdfauthor={Sen Zhang},pdftitle={Sharp endpoint moment conditions for the central limit theorem under logarithmic rho-mixing},pdfsubject={Probability theory, preprint}}

\section{When is the critical multiplier attained?}\label{intro}
Let $X=(X_i)_{i\in\Z}$ be a centered, strictly stationary real sequence. Write $S_n=\sum_{i=1}^n X_i$. Its maximal correlation $\rho(k)$ is the supremum of $|\E FG|$ over centered unit-variance readings of $(X_i)_{i\le0}$ and $(X_i)_{i\ge k}$, respectively. Fix $0<\beta\le1$, $h_\beta(k)=[\log(e+k)]^{-\beta}$, and a finite nondecreasing $W:[0,\infty)\to[1,\infty)$ of at most polynomial growth. For $d>0$ we impose
\[
 \rho(k)\le d h_\beta(k)\ (k\ge1),\qquad
 \E X_0^2 W(|X_0|)<\infty,\qquad
 \sigma_n^2=\operatorname{Var}\left(\sum_{i=1}^n X_i\right)\to\infty .
\]

Let $\cD_*$ consist of the $d$ for which such a sequence exists with $S_n/\sigma_n$ failing to converge in law to $N(0,1)$. For $\cD_{\rm aff}$ require an example for which no deterministic real $c_n,d_n$ make $c_nS_n+d_n$ converge to a nondegenerate law. Thus $\cD_{\rm aff}\subseteq\cD_*$ and both sets are upward closed.

For orientation, the dyadic summability criterion of Ibragimov \cite{ibragimov} guarantees the central limit theorem (CLT) under our stationarity and variance assumptions when $\sum_j\rho(2^j)<\infty$. The series for $h_\beta$ diverges throughout the present range. Peligrad \cite{peligrad} and Matsui \cite{matsui} studied how additional moments can compensate for nonsummability. For a rate specified up to a multiplicative constant, Okechukwu \cite{criterion} gave a sharp moment criterion. When the constant is specified, \cite[Theorem 1.1]{constants} bounds both infima between $\pi R/4$ and $\pi R/3$ with the $R$ below. In particular the supercritical counterexamples are already known. The value of the infimum alone leaves open the status of equality.

In the range $1/3<\beta<1/2$, \cite[Theorem 2.1]{zhang} gave a two-term sufficient condition. Here we match it by a construction at the exact rate, extend the sufficient estimates to the boundary exponents and identify a change in the equality case at $\beta=1/3$. Throughout, logarithms are natural. For $h=h_\beta$ and $z\ge1$ put
\[
 \begin{aligned}
 H_h(z)&=\int_1^z h(\lfloor t\rfloor)\,\frac{dt}{t},&
 R&=\liminf_{x\to\infty}\frac{\log W(x)}{H_h(x^2)},&
 a&=\pi R/3,\qquad u=a/\pi,\\
 y(x)&=2\log\max(1,x),&
 I_s(y)&=\int_1^{\max(1,y)}t^{-s}\,dt,& T(y)&=uI_\beta(y).
 \end{aligned}\tag{E1}\label{eq:E1}
\]

Assume first $0<R<\infty$. We call the threshold attained if it lies in the corresponding failure set. For $0<\beta\le1/2$ let
\[
 c=2u^2\log 2,\qquad
 v_*=c+12u^2(1-2\beta)/(1-\beta).
\]

\begin{theorem}[General weights]\label{endpoint}
If $1/3<\beta\le1$, then
\[
 \begin{aligned}
 F_\beta(y)&=
 \begin{cases}
 3T(y)+v_* I_{2\beta}(y),&1/3<\beta\le1/2,\\
 3T(y),&1/2<\beta\le1 ,
 \end{cases}\\
 \mathcal D_*=\mathcal D_{\rm aff}
 &=
 \begin{cases}
 (a,\infty),&\liminf_{x\to\infty}W(x)e^{-F_\beta(y(x))}>0,\\
 [a,\infty),&\liminf_{x\to\infty}W(x)e^{-F_\beta(y(x))}=0 .
 \end{cases}
 \end{aligned}\tag{E2}\label{eq:E2}
\]

A positive lower limit includes $+\infty$.
\end{theorem}

\begin{theorem}[Two-term weights]\label{twoterm}
Let $0<\beta\le1/2$, $a>0$, $u=a/\pi$ and $v\in\R$. Suppose
\[
 W(x)\asymp\exp\{3T(y(x))+v I_{2\beta}(y(x))\}\qquad(x\to\infty).
\]
Then $R=3u$, and both failure sets are $[a,\infty)$ precisely in the following cases,
\[
 \begin{cases}
 v<v_* & (1/3<\beta\le1/2),\\
 v\le v_* & (0<\beta\le1/3).
 \end{cases}\tag{E3}\label{eq:E3}
\]

In the remaining cases both are $(a,\infty)$.
\end{theorem}

In both theorems the conclusions are unchanged if the rate requirement is relaxed to $\rho(k)\le d(\log k)^{-\beta}$ for all sufficiently large $k$. All failures asserted here can be realized by time-reversible sequences under the pointwise requirement. More generally, for every $0<\beta\le1$ the two infima equal $\pi R/3$ even without a two-term assumption. For $R=0$ both sets consist of all positive numbers, and for $R=\infty$ both are empty. These statements follow from the strict comparisons in Section~\ref{deduce}.

\lead{Examples}
At $\beta=1/2$ the second term is $2u^2\log2\,\log y$ for $y\ge1$. It cannot be dropped. At $\beta=1$ the critical weight is comparable to $(\log x)^{3a/\pi}$. In base-two notation, under an eventual bound $\rho(k)\le\alpha/\log_2 k$ the critical logarithmic moment exponent is $3\alpha\log2/\pi$, with the CLT at equality. For $\beta=2/5$, $a=\pi/3$, the example in \cite[Section 2]{zhang} has $R=1$ and $v_*=(4+2\log2)/9$. The weight $\exp F_\beta(y(x))$ gives an open endpoint. Dividing it by $\log y(x)$ at large $x$ gives the same $R$ and a closed endpoint. Compact initial intervals can be adjusted monotonically.

\lead{How the endpoint arises}
At length $n$, a cluster supplies a factor $e^{G(n)}$ and the variance left by earlier layers has scale $ne^{-Q(n)}$. This moves the test amplitude from $\sqrt n$ to $\sqrt n\exp(-G(n)-Q(n)/2)$. Evaluating the moment there produces the term $12u^2(1-2\beta)/(1-\beta)$. Section~\ref{profile} establishes the cluster estimate, Sections~\ref{gauss} and~\ref{mask} construct a single layer and Section~\ref{layers} separates two subsequential limits. The sufficient direction uses finite estimates stated in Section~\ref{finite}, followed by a variance comparison and a blocking argument. The technical appendix proves the finite estimates and specifies the parts of \cite{zhang} used. In particular the sufficiency argument does not require a conjectural third-order stationary bound.

\section{A renewal cluster at the prescribed rate}\label{profile}

For the construction let $\kappa$ be a positive locally absolutely continuous function on $[0,\infty)$ with divergent integral, $0\le-\kappa'\le C\kappa/(1+s)$ almost everywhere and $\kappa(s)=O((1+s)^{-\beta_0})$ for some $\beta_0>0$. The target is $\rho(k)\le\kappa(\log k)$. For the exact rate take $\kappa(s)=d[\log(e+e^s)]^{-\beta}$. Define
\[
 \Theta(n)=\pi^{-1}\int_0^{\log n}\kappa(s)\,ds,\qquad
 \mathcal B(z)=z\,\mathrm B((1+z)/2,(1+z)/2).
 \tag{B1}\label{eq:B1}
\]
Here $\mathrm B$ denotes the beta function. Write $g$ for the local inverse of $\mathcal B$ at zero, extended as a positive constant beyond a fixed small interval. Put
\[
 G(n)=\int_0^{\log n}g(\kappa(s))\,ds,\qquad
 Q(n)=\frac2\pi\int_0^{\log n}\arcsin(\min(1,\kappa(s)))\,ds .
 \tag{B2}\label{eq:B2}
\]
The next estimate concerns the uncentered cut of a single cluster. Its proof must include trajectories with one or more points strictly inside the unobserved gap. The passage to centered maximal correlation for the superposition is made in Section~\ref{mask}.

\subsection{A cut bound for a killed renewal process}\label{renewal}

Let $\alpha$ be continuous, positive, nonincreasing, constant on $(-\infty,0]$, with $\sup\alpha\le\alpha_{\max}$. Suppose
\[
 \alpha(s-z)\le (1+z/s_0)^{C_1}\alpha(s)\quad(z\ge0).
 \tag{B3}\label{eq:B3}
\]

Fix an integer $D\ge2$, put $d_j=j+1/2$ and define
\[
 U(x)=\exp\!\left(-\int_{-\log2}^{\log x}\alpha(s)\,ds\right),\qquad
 S(j)=U(d_{\min(j,D)}),\qquad p=S(D),\quad p_l=S(l-1)-S(l).
 \tag{B4}\label{eq:B4}
\]

Start a cluster at each integer with intensity $\lambda>0$. From each point stop with probability $p$, or jump $l\ge1$ sites to the right with unconditional probability $p_l$. Force a stop at $N_K$ points. All points carry the same amplitude and, optionally, a common independent fair sign. Sum the cluster laws over starting sites with the stated intensity to get a measure $\mu$. Its restriction to clusters meeting a bounded window has finite mass. Denote by $q_\mu(k)$ the uncentered cut norm for the parts in $(-\infty,0]$ and $[k,\infty)$, with tests zero on empty parts.

\begin{lemma}\label{renewcut}
For $s_0$ sufficiently large and $\alpha_{\max}$ sufficiently small depending only on $C_1$, uniformly in $D,N_K$ and $k\ge1$,
\[
 q_\mu(k)\le\mathcal B(q)+4q e^{-1/(3q)}
 \le \mathcal B(q)(1+q^2),\qquad q=\alpha(\log(k-1/2)).
 \tag{B5}\label{eq:B5}
\]

\end{lemma}
\begin{proof}
Fix a whole nonempty left history with $i$ points ending at $-a$. Write $m$ for the intensity times the sign probability and the product of the observed step probabilities. If $i<N_K$ its marginal mass is $mS(a)$. Otherwise the mass is $m$ and no crossing is possible. In the joint sum with right weight $w(b')$ at first point $k+b'$, dropping the count restriction can only increase the crossing contribution. The continuation from that point has total probability at most one. Thus the weighted row sum is at most
\[
 m\sum_{b'\ge0}v_k(a,b')w(b'),
\]
where $v_k$ sums products of step probabilities over paths between the two endpoints with intermediate points in $(0,k)$. Given the count, the gaps are independent with a common law, so reflection about $k/2$ preserves the translated measure. The same estimate holds for columns. By the weighted Schur test (Cauchy--Schwarz with reciprocal square-root weight ratios), it suffices to bound this sum without $m$ by $S(a)w(a)$ times the first coefficient in \eqref{eq:B5}.

Set $\vartheta=(1-q)/2$, $A=a+k/2$ and $w(b')=(b'+k/2)^{-\vartheta}$. Without the count restriction let $U_k(y)$ be the expected weight on first entry into the right side starting from $1\le y<k$, zero on failure. The sum is
\[
 T_1+T_2=\sum_{b'\ge0}p_{a+k+b'}w(b')
          +\sum_{1\le y<k}p_{a+y}U_k(y).
 \tag{B6}\label{eq:B6}
\]

Define $f(x)=\alpha(\log x)U(x)/x$ on $[1/2,D+1/2]$ and zero beyond. On each unit interval centered at $b'+k/2$, $f(A+v)$ and $v^{-\vartheta}$ are decreasing. Their mean product dominates the product of means and the latter power is convex. Hence
\[
 T_1\le\int_{(k-1)/2}^\infty f(A+v)v^{-\vartheta}\,dv .
\]

The endpoint at zero for $k=1$ is integrable. On the support $A\ge d_a$, $A+v\ge k-1/2$. With $t=v/A$ and $z=\alpha(\log(A+v))\le q$ we have $U(A+v)\le S(a)(1+t)^{-z}$. For $\log(1+t)\le1/q$, $z(1+t)^{-z}\le q(1+t)^{-q}$. The remaining normalized integral costs at most $q(e^{1/q}-1)^{-\vartheta}/\vartheta\le4q e^{-1/(3q)}$. Completing the beta integral gives
\[
 T_1\le S(a)w(a)\{\mathcal B(q)-\sigma(a)+4q e^{-1/(3q)}\},
 \qquad
 \sigma(a)=q\int_0^{(k-1)/(2A)}
            \frac{t^{-\vartheta}}{(1+t)^{1+q}}\,dt .
 \tag{B7}\label{eq:B7}
\]

For $k=1$ this suffices. Assume $k\ge2$.

\lead{Intermediate renewals}
Put $u_0=1$, $u_j=\sum_{l=1}^j p_lu_{j-l}$, $\mathcal U_x=\sum_{j=0}^{x-1}u_j$. For $x=k-y$ write $D_x=\sum_{b'\ge0}p_{x+b'}w(b')$. We claim
\[
 U_k(y)\le V_x:=w(0)\{1-S(k-1)\mathcal U_x+2q\}.
 \tag{B8}\label{eq:B8}
\]

Indeed $U_k(y)=D_x+\sum_{l<x}p_l U_k(y+l)$ and
\[
 \begin{aligned}
 V_x-\sum_{l<x}p_lV_{x-l}
    &=w(0)\{(1+2q)S(x-1)-S(k-1)\},\\
 D_x&=w(0)S(x-1)-\sum_{j\ge0}S(x+j)\{w(j)-w(j+1)\}.
 \end{aligned}
\]

The last boundary term vanishes since $w(j)\to0$. Even if $k>D$, monotonicity gives $S(x+j)\ge S(k-1+j)\ge S(k-1)(1-q\log(1+j/(k-1/2)))$. Integrate the derivative of the logarithm, interchange summation and integration and use $w(\lceil t\rceil)\le w(t)$ before rescaling. Then
\[
 \begin{aligned}
 \frac{\sum_{j\ge0}\{w(j)-w(j+1)\}\log(1+j/(k-1/2))}{w(0)}
 &\le\int_0^\infty\frac{(1+t)^{-\vartheta}}{2-1/k+t}\,dt\\
 &\le\int_0^\infty\frac{(1+t)^{-\vartheta}}{3/2+t}\,dt<2 .
 \end{aligned}
\]

At $q=0$ the last integral equals $2\sqrt2\arctan(1/\sqrt2)<2$, so dominated convergence suffices. Since $S(k-1)\le S(x-1)$, $D_x$ is at most the displayed difference for $V_x$. Induction proves \eqref{eq:B8}.

For $n\ge1$ we have
\[
 \mathcal U_{n+1}\ge\frac{1-e_n}{S(n)},\qquad
 e_n=\frac{\sum_{l\le n}lp_l}{n S(n)}
     =\frac1n\sum_{j<n}\left(\frac{S(j)}{S(n)}-1\right),\qquad e_0=0 .
 \tag{B9}\label{eq:B9}
\]

To see this let $z=1-S(n)$ and $m_n=\sum_{l\le n}lp_l/z$. The first $i$ steps all jump at most $n$ with probability $z^i$. Given this event the sum exceeds $n$ with probability at most $im_n/n$. Sum $z^i(1-im_n/n)$ from $i=0$. For $n=0$ use $\mathcal U_1=1$.

Take $\delta_0=10^{-3}$ and $C_1/s_0+\alpha_{\max}\le\delta_0$, and put $\alpha_n=\alpha(\log d_n)$. On $1/2\le d_ne^{-z}\le d_n$ the derivative of $U(d_ne^{-z})/U(d_n)$ in $z$ is at most $\alpha_n e^{\delta_0 z}$ by \eqref{eq:B3}. Truncating at $D$ decreases the ratios, hence
\[
 \begin{aligned}
 \frac{S(j)}{S(n)}-1
 &\le\frac{\alpha_n}{\delta_0}\big\{(d_n/d_j)^{\delta_0}-1\big\},\\
 e_n&\le\frac{\alpha_n}{\delta_0}
 \left\{\frac{(1+1/(2n))^{\delta_0}}{1-\delta_0}-1\right\}
 \le\begin{cases}1.42\alpha_n& (n\ge1),\\1.01\alpha_n&(n\ge100).\end{cases}
 \end{aligned}\tag{B10}\label{eq:B10}
\]

The midpoint sum for $x^{-\delta_0}$ on $[0,n]$ is bounded by the integral. The expression in braces decreases with $n$, so evaluation at one and at 100 gives the stated constants. For $n=k-y-1$ and $r=(k-1/2)/d_n$, \eqref{eq:B8} and \eqref{eq:B9} give
\[
 \begin{aligned}
 U_k(y)/w(0)&\le M(y):=1-S(k-1)/S(n)+e_n+2q,\\
 M(y)&\le q\{r^{\delta_0}(\log r+1.42)+2\}.
 \end{aligned}\tag{B11}\label{eq:B11}
\]

Here $\alpha_n\le q r^{\delta_0}$ and $1-S(k-1)/S(n)\le\alpha_n\log r$. Using $\log r\le4r^{1/4}$ and the midpoint bound yields $\sum_y M(y)\le Cqk$. If $k\ge200$ and $y\le k/100$, then $n\ge100$ and $r\le1.02$, so using $1.01$ in place of $1.42$ gives $M(y)<3.05q$.

\lead{Two ranges for the last point}
If $a\le k/100$, use $U(A+v)\le S(a+k-1)$, $A\ge k/2$ and $t=2v/k$ in the direct integral to obtain
\[
 T_1\le q S(a+k-1)w(0)\int_{1/2}^{\infty}\frac{t^{-\vartheta}}{1+t}\,dt
       \le 2.1 q S(a+k-1)w(0).
\]

At $q=0$ the integral equals $\pi-2\arctan(1/\sqrt2)<2.1$. Put $m'=\lfloor k/100\rfloor$ for $k\ge200$ and zero otherwise. The first $m'$ terms of $T_2$ cost at most $3.05q w(0)(S(a)-S(a+m'))$. On the remaining cells $x\ge a+y-1/2\ge k/400$ and $x\ge d_a$, so \eqref{eq:B3} gives $p_{a+y}\le CqS(a)/k$. Sum by \eqref{eq:B11} and use $S(a+k-1)\le S(a+m')$ to get
\[
 T_1+T_2\le(3.05+Cq)q w(0)S(a)\le \mathcal B(q)w(a)S(a),
 \tag{B12}\label{eq:B12}
\]
since $w(a)/w(0)\ge1/\sqrt{1.02}$ and $\pi/\sqrt{1.02}>3.11$.

If $a>k/100$, the bound $p_{a+y}\le CqS(a)/a$ gives $T_2\le Cq^2 S(a)k^{1-\vartheta}/a$. In \eqref{eq:B7} the upper integration endpoint in $\sigma(a)$ is between $k/(4A)$ and one, and $A<51a$. Hence $w(a)\sigma(a)\ge c q k^{1-\vartheta}/a$, absorbing $T_2$ for sufficiently small $\alpha_{\max}$. This proves \eqref{eq:B5}.
\end{proof}

\subsection{Choosing the profile and estimating the span}\label{span}
With the notation of \eqref{eq:B1}--\eqref{eq:B2}, for $0\le\vartheta_0\le1/2$ solve on $s\ge0$
\[
 \mathcal B(\alpha(s))(1+2e^{-1/(3\alpha(s))})
       =(1-\vartheta_0)\kappa(s+s_0),
 \tag{B13}\label{eq:B13}
\]
and extend constantly to the left. The left side has derivative $\pi$ at zero and the local inverse has bounded logarithmic derivative with respect to log input. Thus $|(\log\alpha)'|\le C_1/(1+s_0+s)$ for a fixed $C_1$ before increasing $s_0$, which implies \eqref{eq:B3}. Since $\mathcal B(q)\ge2q$ for small $q$ and $\max(0,\log(k-1/2))+s_0\ge\log k$, \eqref{eq:B5} yields $q_\mu(k)\le(1-\vartheta_0)\kappa(\log k)$.

Let $D=\lfloor n/50\rfloor$ and take $\vartheta_0=0$ or $(2+\Theta(n))^{-1}$. The inverse in \eqref{eq:B13} differs from $g(x)$ at small input $x$ by $O(xe^{-1/(2x)})$ by the mean value theorem and $\alpha\sim x/\pi$. The error is integrable along the profile. Removing the factor $1-\vartheta_0$ costs $O(\vartheta_0\Theta(n))$, and the fixed translation, initial interval and change of upper endpoint each cost $O(1)$. Thus
\[
 -\log p=G(n)+O(1),\qquad p\to0,\qquad \log(1/p)=o(\log n).
 \tag{B14}\label{eq:B14}
\]
Take $N_K=\lceil p^{-2}\rceil$ and denote the count and span by $K,J$. The geometric count starting at one is capped at $N_K$. Its tail $(1-p)^{j-1}$ up to that cap shows that $pK$ converges in law to a mean-one exponential variable and $\E(pK)^3\le6$, hence $\E(pK)\to1$ and $\E(pK)^2\to2$. By \eqref{eq:B10}, $e_D=o(1)$. Given the count, the mean gap is $Dp e_D/(1-p)$. It follows for all sufficiently large $n$ that
\[
 \mathbb EJ\le D,\qquad
 \E(K^2J)\le \frac{6D e_D}{(1-p)p^2}=o(Dp^{-2}),\qquad
 \E[K^2\,;\ J\le n/2]\ge 3p^{-2}/4 .
 \tag{B15}\label{eq:B15}
\]

The last inequality uses Markov's inequality.

\section{A Gaussian process with small partial sums}\label{gauss}

We need an independent centered stationary real Gaussian sequence $g_t^0$ such that, for an arbitrarily large cutoff $s_1$,
\[
 \rho_{g^0}(k)\le \kappa(\max(s_1,\log k)),\quad
 c\min(1,e^{s_1}|\xi|)^{1/2}\le f(\xi)\le C,\quad -\pi\le\xi\le\pi .
 \tag{B16}\label{eq:B16}
\]

Here $f$ is the spectral density relative to $d\xi/(2\pi)$. Its partial-sum variance will lie between $cm^{1/2}$ and $\min(Cm,C(s_1)\mathcal V(m))$ with
\[
 \mathcal V(m)=m e^{-Q(m)}. \tag{B17}\label{eq:B17}
\]
For the covariance matrix $\Sigma$ on any finite set and each vector $v$ supported on at most $e^{s_1}$ coordinates we also need the uniform estimate
\[
 \|\Sigma^{-1/2}v\|_2\le C\|v\|_2 ,
 \tag{B18}\label{eq:B18}
\]

\subsection{The filter and the phase}
Choose a positive integer $j$ with $2j\beta_0\ge1$. For large $s$ set $M(s)=j\log(1/\kappa(s))$ and $\xi_0(x)=x-C_4 x^{2j+1}$. Put
\[
 \gamma(s)=\pi^{-1}\arcsin \xi_0(\kappa(s+M(s)+1))\quad(s\ge s_1),
 \qquad \gamma(s)=0\quad(0\le s<s_1).
\]

Choose $C_4$ large first and then $s_1$ so large that $0\le\gamma\le1/8$ and $\gamma$ is nonincreasing on $[s_1,\infty)$. For $|z|<1$ let
\[
 K_s(z)=\frac{e^{-s}z}{1-(1-e^{-s})z},\qquad
 H(z)=\exp\left(-\int_0^\infty\gamma(s)K_s(z)\,ds\right),\qquad
 f(\xi)=|H(e^{i\xi})|^2 .
\]

Since $\Re K_s\ge-e^{-s}/(2-e^{-s})$, $H$ is bounded and analytic. Its radial limits exist at nonzero angles. Filtering independent standard normals by its real Taylor coefficients gives the required spectral density.

A covariance of normalized linear readings is the integral of $e^{ik\xi}(P_1H)(P_2H)\overline H/H$ for analytic polynomials $P_i$ with $\|P_iH\|_2=1$. Replacing the last quotient by a trigonometric polynomial of degree at most $k-1$ gives zero integral. Thus the uniform approximation error bounds linear correlation. To extend to maximal correlation, whiten two finite Gaussian vectors and use singular value decomposition on the cross covariance. This gives independent normal pairs, with independent unpaired coordinates if needed. For a pair of correlation $r$ the normalized Hermite cross moments are $\1_{\{m=n\}}r^n$ by the two exponential generating functions. Use products and remove the constant term, then apply polynomial density and finite-window approximation.

Write $\overline H/H=e^{i\Psi}$. For $0<\xi<\pi$,
\[
 \Psi(\xi)=\int\gamma(s)\psi_s(\xi)\,ds,\qquad
 \psi_s=2\Im K_s(e^{i\xi})\ge0,\qquad \int_0^\infty\psi_s\,ds=\pi-\xi .
\]

The last identity follows by integrating $K_s=-\partial_s\log(1-(1-e^{-s})z)$. Use oddness for negative angles. For $t=\log k\le s_1$ the constant $\cos(\pi\gamma(s_1))$ approximates the arc to within $\sin(\pi\gamma(s_1))\le\kappa(s_1)$.

For $t>s_1$ split the phase at $S=t-M(t)$ into $\Psi_<$ and the remaining part. Use
\[
 \bar\gamma=\sup_{s\ge S}\gamma(s)=\gamma(\max(S,s_1)),\qquad
 x=\kappa(S+M(S)+1).
\]

In fact $M(t)=O(\log(1+t))$ by the logarithmic derivative bound and $0\le M(t)-M(S)=o(1)$, so $\kappa(t)/2\le x\le\kappa(t)$ and $\sin(\pi\bar\gamma)\le\xi_0(x)$. For $s<S$, $\gamma(s)\le Cx(1+S-s)^C$. Differentiating the geometric series gives $|\psi_s'|\le2e^s$ and $|\psi_s''|\le4e^{2s}$. Thus the second derivative of $e^{i\Psi_<}$ is bounded by $Cxe^{2S}$. Convolve it with the normalized kernel $(\sin(m\xi/2)/\sin(\xi/2))^4$, $m=\lfloor(k+1)/2\rfloor$. This even kernel has degree at most $k-1$, unnormalized integral at least $cm^3$ and unnormalized height at most $C\min(m^4,|\xi|^{-4})$. Its second moment is $O(k^{-2})$. Multiply the convolution by $\cos(\pi\bar\gamma)$. The arc error and Taylor remainder sum to at most
\[
 \sin(\pi\bar\gamma)+Cxe^{-2M(t)}
 \le x-C_4x^{2j+1}+C2^{2j}x^{2j+1}\le\kappa(t).
\]

The constant $C$ can be fixed independently of $C_4$ using $\gamma\le C\kappa$. When $S<s_1$ the first phase vanishes. This proves the correlation assertion in \eqref{eq:B16}.

\subsection{Variance and inverse covariance}
For $v=e^{-s}\le1/2$, use the denominator $v^2+2(1-v)(1-\cos\xi)$. On $|\xi|\le v$ we have $|1-\Re K_s|\le C\xi^2/v^2$ and elsewhere $|\Re K_s|\le C(v+v^2/\xi^2)$. The integrated error is uniformly bounded, whence
\[
 f(\xi)\asymp \exp\left(-2\int_{s_1}^{\max(s_1,\log(1/|\xi|))}\gamma(s)\,ds\right).
\]

This proves the spectral bounds in \eqref{eq:B16}. Denote the right side by $F(\xi)$. For $|\xi|\ge1/m$, $F(\xi)\le F(1/m)(m|\xi|)^{1/4}$. The squared partial-sum kernel is at most $C\min(m^2,|\xi|^{-2})$ and at least $cm^2$ on $|\xi|\le1/m$. We obtain the upper bound $CmF(1/m)$ and lower bound $cm^{1/2}$. On the tail $|\pi\gamma(s)-\arcsin\kappa(s)|$ is bounded by
\[
 C\{\kappa(s)(1+M(s))/(1+s)+\kappa(s)^{2j+1}\},
\]
which is integrable. This proves the asserted bound using \eqref{eq:B17}. Finally extend $v$ by zero. Parseval and weighted Cauchy--Schwarz yield
\[
 v^\top\Sigma^{-1}v=\sup_{z\ne0}\frac{|z^\top v|^2}{z^\top\Sigma z}
 \le\int\frac{|\widehat v|^2}{f}\frac{d\xi}{2\pi}
 \le C(\|v\|_2^2+e^{-s_1}\|v\|_1^2).
\]

Use \eqref{eq:B16} and $\|v\|_1^2\le e^{s_1}\|v\|_2^2$ for \eqref{eq:B18}. Positivity almost everywhere ensures invertibility.

\section{Delayed compensation without violating a cut}\label{mask}

Take $\vartheta_0=(2+\Theta(n))^{-1}$, $\lambda=1/n$ and a Poisson process $\Pi$ of signed clusters of intensity $\mu$ as in Section~\ref{profile}. Denote the final point of a cluster by $e(\omega)$ and its sum by $S_\omega=b\zeta K$ with $\zeta$ its fair sign. For given $b,\varepsilon>0$ define
\[
 \begin{aligned}
 Z_t&=\sum_{\omega\in\Pi}\omega_t,\qquad
 V_t=\delta g_t^0-\sum_{\omega\in\Pi} S_\omega q_{t-e(\omega)},\qquad
 \widehat X_t=Z_t+V_t,\\
 q_j&=c'\kappa(\log j)/j\quad(j_0\le j\le M_0),\qquad
 q_j=0\ \text{otherwise},\qquad \sum_j q_j=1 .
 \end{aligned}\tag{B19}\label{eq:B19}
\]

\begin{lemma}[One layer]\label{layer}
For all sufficiently large $n$ the parameters can be chosen so that $\widehat X$ is centered, strictly stationary and $\rho_{\widehat X}(k)\le\kappa(\log k)$ for every $k\ge1$. The clusters hitting zero are independent of $V_0$, and
\[
 \E V_0^2\le\varepsilon,\qquad \E e^{2|V_0|}\le1+\varepsilon,\qquad
 \E\Big(\sum_{t=1}^nV_t\Big)^2\le\varepsilon.
\]
The partial-sum variance of $\widehat X$ tends to infinity and is bounded by $C_*\mathcal V(m)$ at each length $m$, where $C_*$ may depend on the layer.
\end{lemma}

\subsection{Information in the two Poisson fragments}
For independent pairs of observations the joint maximal correlation is bounded by the supremum of the individual bounds. For finite products decompose each $L^2$ into constants and the centered subspace. Only equal nonempty subsets of centered coordinates contribute, with operator norms bounded by the products of the corresponding correlations. Approximate countable products by finite-coordinate conditional expectations.

On each side retain only the multiset of nonempty cluster fragments, including multiplicity and visible positions. No external identifiers link the two sides. Their centered maximal correlation is at most $q_\mu(k)$. Indeed, for two finite windows let $B$ be the intensity meeting their union. Use $l>B$ independent trials each giving a cluster from the normalized intensity with probability $B/l$, and the empty configuration otherwise. Subtract the empty-fragment value from each test. The square of each resulting mean is bounded by $B/l$ times its second moment. Thus the single trial has centered correlation at most
\[
 (q_\mu(k)+B/l)/(1-B/l).
\]

Here a window test ignores the rest of the half-line. Apply the product bound. The total count converges in total variation to the Poisson law and the conditional mark laws agree. Pass first to bounded tests and then to square-integrable ones. Increasing windows generate both fragment multisets because the span is deterministically bounded.

The same approximation gives for a bounded function of a finite-intensity restriction
\[
 \operatorname{Var}H(\Pi)\le
 \int \E|H(\Pi+\delta_\omega)-H(\Pi)|^2\,\mu(d\omega).
 \tag{B20}\label{eq:B20}
\]

Indeed, for independent trials $\Var H\le\sum_i\E\Var_i H$ by the orthogonal differences of conditional expectations and Jensen. In each term use as comparison the value when trial $i$ is empty, then take the limit. This proof also applies conditionally with an independent part held fixed.

\subsection{Separating Gaussian noise and earlier clusters}
Take centered bounded unit-variance readings $F,G$ on finite windows of $\widehat X$ to the left of or at zero and to the right of or at $k$. Write $\bar F=\E[F\mid\Pi]$, $s_F^2=\E\Var(F\mid\Pi)$, and similarly for $G$. Denote the left fragment multiset by $L$. Take $j_0\ge D$. If a fragment supplies compensation in the past, its last point must be at $e\le-j_0$. Any further point would be at most $e+D\le0$, contradicting finality in the fragment. Thus $\bar F$ is measurable with respect to $L$. Conditional Gaussian correlation and Cauchy--Schwarz give
\[
 |\E FG|\le \rho_{g^0}(k)s_Fs_G+|\E\bar F\bar G|,\qquad
 s_F^2+\|\bar F\|_2^2=s_G^2+\|\bar G\|_2^2=1 .
 \tag{B21}\label{eq:B21}
\]

Choose $1\le r\le k$ and partition the complete clusters independently into $\Pi_1,\Pi_2$ according as $e<r$ or $e\ge r$. Let $\bar G_1=\E[\bar G\mid\Pi_2]$. On the fixed future window the Gaussian covariance is $\delta^2\Sigma$. Adding a cluster of $\Pi_1$ only changes the compensation, by a whitened shift $-b_\omega$ with
\[
 b_\omega=\delta^{-1}\Sigma^{-1/2}(S_\omega q_{t-e})_{t\text{ in the future window}} .
\]

For the intensity $\mu_1$ of $\Pi_1$ suppose temporarily that
\[
 \|b_\omega\|\le b_*\le1,\qquad
 \int |\langle v,b_\omega\rangle|^2\,d\mu_1\le \beta_1^2\|v\|^2 .
 \tag{B22}\label{eq:B22}
\]

Only finitely many types with $k-M_0\le e<r$ contribute. Given $\Pi$, represent $G$ by $g(Y)$ for a standard normal vector $Y$. The change of mean is the inner product of $g-\E g$ with $L_b(Y)=\exp(-b^\top Y-\|b\|^2/2)-1$. Also
\[
 \E L_b L_c=e^{\langle b,c\rangle}-1
              =\sum_{j\ge1}\langle b^{\otimes j},c^{\otimes j}\rangle/j! .
\]

For the Gram matrix of $\sqrt{\mu_1(\omega)}L_{b_\omega}$ the term of order $j$ before division by $j!$ has norm at most $\beta_1^2 b_*^{2j-2}$. Indeed for a tensor of order $j$ contract the last $j-1$ entries by Cauchy--Schwarz and apply \eqref{eq:B22} to the first entry, summing the squared norms. The synthesis map and its adjoint have equal norms. Summing shows that the squared mean changes integrated over $\mu_1$ cost at most $(e-1)\beta_1^2\Var(G\mid\Pi)$. Apply \eqref{eq:B20} with $\Pi_2$ fixed and average to obtain
\[
 \|\bar G-\bar G_1\|_2\le\sqrt{e-1}\,\beta_1s_G .
 \tag{B23}\label{eq:B23}
\]

Only the conditional variance is used here.

\lead{Operator estimate}
At each end location the intensity is $\lambda$ and the conditional shape law is unchanged, by translating each shape. Require $e^{s_1}\ge2M_0$. Before whitening all shifts from $\Pi_1$ are supported in $[k,k+M_0)$, so \eqref{eq:B18} bounds the whitening operator there by $C/\delta$. Combine shapes at fixed end by Cauchy--Schwarz and then apply the matrix $(q_{k-r+1+i+j})_{i,j\ge0}$, with $t=k+i$, $e=r-1-j$. Its entries are bounded by $(\sup_{l\ge k-r+1} l q_l)/(1+i+j)$. The Hilbert matrix has norm at most $\pi$ by the Schur test with weights $(j+1/2)^{-1/2}$, the midpoint estimate for a convex integrand and $\int_0^\infty t^{-1/2}/(1+t)\,dt=\pi$. Taking adjoints yields
\[
 \begin{aligned}
 \beta_1&\le C\pi\delta^{-1}(\lambda\E S_\omega^2)^{1/2}
                  \sup_{l\ge k-r+1}l q_l,\\
 b_*&\le C\delta^{-1} b N_K\left(\sum_jq_j^2\right)^{1/2}.
 \end{aligned}\tag{B24}\label{eq:B24}
\]

The second bound holds for any single partial compensation of magnitude coefficient at most $bN_K$, since its support still has size at most $M_0$. The common-support argument in the first bound was only for $\Pi_1$.

\subsection{Hidden points and the number of candidate fragments}
Set $k_1=2DN_K+2$. For $k\ge k_1$ use $r=\lceil k/2\rceil$. Since the span is at most $D(N_K-1)$, clusters touching the past and those of $\Pi_2$ have disjoint types. Hence $\bar F$ and $\bar G_1$ are independent. Equations \eqref{eq:B21} and \eqref{eq:B23} give the bound $\rho_{g^0}(k)+\sqrt{e-1}\beta_1$. For $k<k_1$ take $r=k$.

Let $R$ in this subsection denote the multiset of right fragments, and $\bar G_2=\E[\bar G_1\mid R]$. The end, sign and visible count of each cluster of $\Pi_2$ are known. Its only hidden input to future readings is the number $K_{<}$ of points before $k$. A fragment with such points must start its visible part in $[k,k+D)$. Write $\mathcal N$ for the number of these candidates. Conditional on $R$ their completions are independent. Indeed group by visible type. Conditional on the count of any type its subdivision into full types is multinomial, realized by independent marks. Identical fragments may be ordered randomly within the group, without revealing that order to the other side. There are only finitely many candidate types.

For $\mathcal N\le N_0$ apply the conditional independent-coordinate variance bound to the marks. For each candidate use the comparison that replaces its hidden count by zero in the compensation, keeping $\Pi_1$ and the other variables fixed. This comparison is independent of the mark and need not correspond to an admissible cluster. Move the average over $\Pi_1$ outside the square by Jensen. Relative to the actual configuration the whitened shift has norm at most $b_*$. Since $\E L_b^2=e^{\|b\|^2}-1$, the squared change of mean is at most $(e^{b_*^2}-1)\Var(G\mid\Pi)$. Summing and averaging yields
\[
 \|(\bar G_1-\bar G_2)\1_{\{\mathcal N\le N_0\}}\|_2
       \le 2b_*\sqrt{N_0}\,s_G .
 \tag{B25}\label{eq:B25}
\]

Since $\bar F$ is centered and $\bar G_2\1_{\{\mathcal N\le N_0\}}$ is a right reading, their inner product is at most $q_\mu(k)\|\bar F\|_2\|\bar G\|_2$ in absolute value by the fragment bound.

\lead{Large counts}
Let $I$ count left fragments ending in $(-D,0]$ and $J_c$ count clusters present on both sides. Write $I=i$, $J_c=j$, $\mathcal N=m$, so $j\le i\wedge m$. The variable $I-J_c$ is independent of $\Pi_2$, while $\mathcal N-J_c$ is independent of all complete clusters touching the past. Both are Poisson with means at most $\lambda(D+\E J)\le2\lambda D\le1$, by counting starts whose clusters intersect a window of length $D$.

Given $L$, candidate left fragments extend independently. The marginal calculation of Lemma~\ref{renewcut} bounds the continuation probability by $(S(a)-p)/S(a)\le1-p$ before the cap, and by zero at the cap. Let $B_i(j)$ be the supremum of the probability of exactly $j$ successes in $i$ independent trials of probabilities at most $1-p$. Then $\PP(J_c=j\mid L)\le B_i(j)$. Apply Cauchy--Schwarz to the product with the event indicator on both sides. For the left square separate $\mathcal N-J_c=m-j$ and condition on $L$. For the right square separate $I-J_c=i-j$ and discard the other restrictions. This gives
\[
 |\E[\bar F\bar G_1\,;\ I=i,J_c=j,\mathcal N=m]|
 \le\left(\frac{B_i(j)}{(m-j)!(i-j)!}\right)^{1/2}\|\bar F\|_2\|\bar G\|_2 .
 \tag{B26}\label{eq:B26}
\]

These coefficients are summable. First sum over $m-j\ge0$. If $j\ge(1-p/4)i$, the number $Y$ of failures is at most $pi/4$. Using $\E4^{-Y}\le(1-3p/4)^i$ gives $B_i(j)\le\exp(-(3-\log4)pi/4)\le e^{-pi/3}$. Otherwise $(i-j)!\ge\lfloor pi/4\rfloor!$. The remaining sum is bounded by a constant times
\[
 \sum_{i\ge0}(i+1)\left(e^{-pi/6}+1/\sqrt{\lfloor pi/4\rfloor!}\right)<\infty .
\]

For fixed $p$ the coefficient sum $\varepsilon_4$ over $m>N_0$ tends to zero uniformly in $k$. This controls arbitrary unit $L^2$ readings even when they concentrate on events of small probability.

Combine \eqref{eq:B23}, \eqref{eq:B25}, \eqref{eq:B26} with \eqref{eq:B21} and apply Cauchy--Schwarz to $(s_F,\|\bar F\|_2)$ and $(s_G,\|\bar G\|_2)$ to get
\[
 |\E FG|\le\max(\rho_{g^0}(k),q_\mu(k))
 +\sqrt{e-1}\,\beta_1+2b_*\sqrt{N_0}+\varepsilon_4
 \qquad (k<k_1).
 \tag{B27}\label{eq:B27}
\]

\subsection{Choosing parameters and finishing the layer}
Put $\eta=\vartheta_0\kappa(\log k_1)$. First fix $N_0$ with $\varepsilon_4\le\eta/4$. Choose $\delta>0$ small enough for the Gaussian contribution to the variance requirements below, uniformly for large $s_1$ by \eqref{eq:B16}.

Restrict $0<c'\le c\le1$. For $k\ge k_1$, $\kappa(\log(k-r+1))\le C\kappa(\log k)$. Thus by \eqref{eq:B24} one can choose $c$ small enough that $\sqrt{e-1}\beta_1$ costs at most $\kappa(\log k)/4$ at these distances and $\eta/4$ at smaller ones. Next increase $j_0\ge D$ so that $b_*\le1$, $2b_*\sqrt{N_0}\le\eta/4$ and the moment requirements below hold. Uniformly in the remaining choices $\sum q_j^2\le C/j_0$. Since $\sum_j\kappa(\log j)/j=\infty$, choose $M_0\ge\max(j_0,k_1)$ and take $c'$ equal to the reciprocal of the corresponding sum from $j_0$ to $M_0$, with $c'\le c$.

Finally choose $s_1$ for \eqref{eq:B16}--\eqref{eq:B18}, $e^{s_1}\ge2M_0$ and $\kappa(s_1)\le\kappa(\log(2M_0))/2$. For $k<k_1$ equation \eqref{eq:B27} gives at most $(1-\vartheta_0)\kappa(\log k)+3\eta/4$. For $k_1\le k\le2M_0$ the bound is $3\kappa(\log k)/4$. For $k>2M_0$ we have $\beta_1=0$ and use \eqref{eq:B16}. Approximation by bounded finite-window readings proves the half-line assertion.

Compensation at zero comes only from clusters ending at negative times and is independent of clusters hitting zero. For $v=\Var V_0$ we have $v\le C\delta^2+\lambda\E S_\omega^2\sum q_j^2$, and the variance of the length $n$ sum of $V$ is at most $n^2v$. Ensure also $\sup|S_\omega q_j|\le1$ when choosing $j_0$. The Poisson exponential formula and $\cosh(4x)-1\le Cx^2$ on $[-1,1]$ imply
\[
 \mathbb Ee^{\pm4V_0}\le e^{Cv},\qquad
 \E(e^{2|V_0|}-1)\le 2\sqrt v\,(\mathbb Ee^{4|V_0|})^{1/2}
       \le 2\sqrt{2v}\,e^{Cv/2}.
 \tag{B28}\label{eq:B28}
\]

Thus all three smallness requirements can be met in the order given.

Every cluster together with its compensation has total sum zero and span at most $DN_K+M_0$. For each shape at most $2(DN_K+M_0)$ starts contribute partially to a window of any length, each by at most $2bN_K$. The independent signs give a uniformly bounded variance for this part. The Gaussian part is independent, with $\delta>0$. Its variance diverges and is bounded by a layer-dependent multiple of $\mathcal V(m)=m^{1+o(1)}$ by Section~\ref{gauss}. Centering follows from symmetry and strict stationarity from translation invariance. This proves Lemma~\ref{layer}.

\section{A reversible counterexample with two limiting laws}\label{layers}

We use the two-atom-mass argument of \cite[Sections 4 and 6]{constants}. The issue here is to preserve the endpoint rate at every cut while choosing the amplitudes at possible jumps of $W$. For the profile in Section~\ref{profile} put
\[
 P(n)=G(n),\quad U(n)=Q(n),\quad
 x_n=\sqrt n\,e^{-P(n)-U(n)/2},\quad
 \Lambda(n)=e^{P(n)+U(n)},\quad \mathcal V(n)=n e^{-U(n)} .
 \tag{E4}\label{eq:E4}
\]

\begin{proposition}\label{failure}
If
\[
 \liminf_{n\to\infty} W(x_n)/\Lambda(n)=0,
 \tag{E5}\label{eq:E5}
\]
then there is a reversible example satisfying the variance and moment requirements of Section~\ref{intro} with $\rho(k)\le\kappa(\log k)$ and no nondegenerate affine limit along the full sequence.
\end{proposition}

\begin{proof}
Both $P,U$ are $o(\log n)$, with derivatives tending to zero in the logarithmic variable, and $P\sim\Theta$, $U\sim2\Theta$. A fixed dilation changes each by $o(1)$. The stopping probability $p$ of Section~\ref{span} is determined before the amplitude or the compensation parameters and satisfies $p\le Ce^{-P(n)}$.

Fix $C_W\ge1$ with $W(x)\le C_W(1+x)^{C_W}$, set $q=C_W+2$ and choose an integer $m_0\ge C_W+4$. Use independent layers. Let $C_j$ be their variance constants from Lemma~\ref{layer}. At step $s$ put
\[
 \begin{aligned}
 A_s&=s(1+\sum_{j<s}C_j),\qquad
 \varepsilon_s=2^{-s}\min(\{1\}\cup\{n_j^{-2}:j<s\}),\\
 b_s&=2p_s\sqrt{A_s\mathcal V(n_s)},\qquad
 \pi_s=\mathbb EK_s/n_s\le1/(n_sp_s).
 \end{aligned}\tag{E6}\label{eq:E6}
\]

Here $K_s$ is the single-cluster count and $p_s$ the stopping probability at length $n_s$. The number $N_s$ of clusters hitting zero is Poisson with mean $\pi_s$ by translation, and $|Z_0^{(s)}|\le b_s N_s$. For a fixed $C\ge1$,
\[
 b_s\le C\sqrt{A_s}\,x_{n_s},\qquad
 \pi_s b_s^2\le C A_s/\Lambda(n_s).
 \tag{E7}\label{eq:E7}
\]

Given the earlier layers, choose arbitrarily large $n'$ along \eqref{eq:E5} with $W(x_{n'})/\Lambda(n')\le2^{-s-1}/A_s$. Take $n_s=\lfloor n'/(16m_0^2 C^2 A_s)\rfloor$. This fixed rescaling gives $2m_0 b_s\le x_{n'}$ and $\Lambda(n')\le2\Lambda(n_s)$, hence
\[
 W(2m_0 b_s)\le 2^{-s}\Lambda(n_s)/A_s .
 \tag{E8}\label{eq:E8}
\]

This step uses only monotonicity of the weight. Require also $n_s>2n_{s-1}$ for $s>1$, $\pi_s b_s^2\le\varepsilon_s$, $\pi_s\le n_s^{-3/4}$, $b_s\le\sqrt{n_s}$ and the bound following \eqref{eq:E9}. These are possible by \eqref{eq:B14}, \eqref{eq:E7} and the estimate below. Apply Lemma~\ref{layer} with tolerance $\varepsilon_s$.

The sum $X=\sum_s\widehat X^{(s)}$ converges in $L^2$ at each site since independent centered layers have variances at most $2\varepsilon_s$. The coordinate limits are centered and strictly stationary. Tensorization and finite-layer approximation preserve the rate and the first layer forces the partial-sum variance to diverge.

\lead{The moment}
Put $V=\sum_s V_0^{(s)}$, $Y_s=\sum_{j<s} b_jN_j$. The variable $V$ is independent of all $N_s$ and by Fatou along an almost surely convergent subsequence $\E e^{2|V|}\le\prod_s(1+\varepsilon_s)\le e$. Since $\sum\pi_s<\infty$ there is almost surely a last hit if any. With no hit use the exponential moment. If the last hit is at $s$, $N_s\le m_0$ and $|V|+Y_s\le m_0 b_s$, the contribution is at most $4m_0^2 b_s^2 W(2m_0b_s)\pi_s=O(2^{-s})$ by \eqref{eq:E7}--\eqref{eq:E8}. Otherwise use the Poisson tail moment on $N_s>m_0$, and $|X_0|\le2(|V|+Y_s)$ when $1\le N_s\le m_0$ and the other bound fails. The remaining contribution at $s$ is at most
\[
 C\pi_s\,\E(1+|V|+Y_s)^q+C b_s^q\pi_s^{m_0+1}.
 \tag{E9}\label{eq:E9}
\]

The expectation is bounded in terms of previous choices and fixed constants by the uniform exponential moment. The second term is at most $C n_s^{q/2-3(m_0+1)/4}\le Cn_s^{-2}$. Thus the right side can be made at most $2^{-s}$ at step $s$. Summing proves the moment condition.

\lead{Two subsequences}
Write $n=n_s$, $m=tn$ for $t=1,2$, $H_s=b_s/p_s$. Replace the signal by the complete cluster sums $C_{s,t}$ of starts in $[1,m]$. Given a shape at most $2J$ starts make a difference and each discrepancy is at most $b_s K$. By independent signs and \eqref{eq:B15},
\[
 \frac1{H_s^2}\E\left|\sum_{i=1}^{m}Z_i^{(s)}-C_{s,t}\right|^2
 \le \frac{2p_s^2}{n}\E(K^2J)=o(1).
 \tag{E10}\label{eq:E10}
\]

Since $\mathcal V(2n)/\mathcal V(n)\to2$ the earlier layers have combined variance $O(H_s^2/s)$. The $V$ part of the current layer has variance at most $4\varepsilon_s$ at both lengths by stationarity and the triangle inequality. Later layers cost at most $2m^2\sum_{j>s}\varepsilon_j\le8\cdot2^{-s}$ by the definition of the tolerances. Hence $\|S_m-C_{s,t}\|_2=o(H_s)$.

The number of starts has Poisson law of mean $t$. The count limit and moment convergence in Section~\ref{span} yield $\sigma_m/H_s\to\sqrt{2t}$ and
\[
 \frac{S_{tn_s}}{\sigma_{tn_s}}\ \Rightarrow\
 L_t=(2t)^{-1/2}\sum_{i=1}^{P_t}\zeta_i E_i,\qquad t=1,2 .
 \tag{E11}\label{eq:E11}
\]

Here $P_t$ is Poisson of mean $t$, $\zeta_i$ are fair signs and $E_i$ are mean-one exponentials, all independent. Conditional on a nonempty sum the law is absolutely continuous. The unique atoms have masses $e^{-1}$ and $e^{-2}$.

If $c_m S_m+d_m$ had a nondegenerate full limit, $|c_m|\sigma_m$ would be bounded on both subsequences. Otherwise two bounded separated open intervals with probabilities bounded below for the standardized sums would have images arbitrarily far apart, contradicting tightness. Tightness then bounds $d_m$. Take convergent parameter subsequences. Neither limiting slope can be zero. The common limit would be a nondegenerate affine image of both laws, impossible by their atom masses.

Finally for an independent copy $X'$ put $\widetilde X_i=(X_i+X'_{-i})/2$. Reflection exchanges the copies, giving reversibility and preserving the rate by tensorization. The bound $|\widetilde X_0|\le\max(|X_0|,|X'_0|)$ preserves the moment, and the variance of each sum is halved. The standardized limits are $(L_t+L'_t)/\sqrt2$, now with atom masses $e^{-2},e^{-4}$. The same contradiction applies.
\end{proof}

\section{Reduction to a sufficient moment bound}\label{deduce}

We first state the positive result. In it $a$ is an arbitrary rate multiplier, $u=a/\pi$, $\tau(y)=uI_\beta(y)$ and $J(y)=I_{2\beta}(y)$. In the stationary proof let $c_2=2u^2\log2$.

\begin{theorem}[Sufficiency]\label{suff}
Suppose $X$ is centered and strictly stationary, $\sigma_n^2\to\infty$, and eventually $\rho(k)\le a(\log k)^{-\beta}$. The normalized sums converge to $N(0,1)$ if
\[
 \E X_0^2 \exp\{F(y(|X_0|))\}<\infty. \tag{C1}\label{eq:C1}
\]
For $1/2<\beta\le1$ take $F=3\tau$. For $0<\beta\le1/2$ set
\[
 v_*=c_2+\frac{12u^2(1-2\beta)}{1-\beta},\qquad
 F(y)=3\tau(y)+v_*J(y)+A_\beta(y). \tag{C2}\label{eq:C2}
\]
Use $A_\beta=0$ for $1/3<\beta\le1/2$. For $0<\beta\le1/3$ one may take either $(v-v_*)J$ for any $v>v_*$ or
\[
 A_\beta(y)=I_{3\beta}(y)[\log\max(e,y)]^{101}. \tag{C3}\label{eq:C3}
\]
\end{theorem}
For $1/3<\beta<1/2$, the assertion with $A_\beta=0$ is exactly the CLT part of \cite[Theorem 2.1]{zhang}. Thus in that open interval the endpoint criterion follows from Proposition~\ref{failure}, the inversion below and the earlier sufficient condition alone. We give a unified proof of sufficiency to include the other ranges. The remainder in \eqref{eq:C3} is $o(J)$ in its range. No optimality is claimed for its logarithmic power.

\subsection{Inverting the amplitude}
We deduce Theorems~\ref{endpoint} and~\ref{twoterm} assuming Theorem~\ref{suff}. For the exact profile at multiplier $a$ write $L=\log n$, $J_i^0=I_{i\beta}(L)$. At infinity $\kappa(s)=as^{-\beta}+O(e^{-s}s^{-\beta})$. The gamma duplication formula and expansion at one give
$\log(\mathcal B(z)/(\pi z))=-2z\log2+\pi^2z^2/24+O(z^3)$.
Inverting and using $\arcsin z=z+z^3/6+O(z^5)$ in \eqref{eq:B2} yields, with $c=2u^2\log2$,
\[
 \begin{aligned}
 G(n)&=T(L)+cJ_2^0+(6\log^22-\pi^2/24)u^3J_3^0+O(1+J_4^0),\\
 Q(n)&=2T(L)+(\pi^2/3)u^3J_3^0+O(1+J_4^0).
 \end{aligned}\tag{E12}\label{eq:E12}
\]

Write $y_n=2\log x_n=L-2G-Q$, $\log\Lambda=G+Q$ as in \eqref{eq:E4}.

For $1/3<\beta\le1/2$ we have $L-y_n=4T(L)+2cJ_2^0+O(1)$. Since $y_n\sim L$,
\[
 \begin{aligned}
 3T(L)-3T(y_n)
 &=12uT(L)L^{-\beta}+O(1+L^{1-3\beta}+L^{-\beta}J_2^0)\\
 &=(v_*-c)J_2^0+O(1),\\
 I_{2\beta}(y_n)&=J_2^0+O(1).
 \end{aligned}
\]

Use $(1-2\beta)I_{2\beta}(L)=L^{1-2\beta}-1$, interpreting the shift at $\beta=1/2$ as a bounded quantity. For $1/2<\beta\le1$ the second integral is bounded and $T(L)L^{-\beta}=o(1)$. Thus
\[
 F_\beta(y_n)=\log\Lambda(n)+O(1)\qquad(1/3<\beta\le1).
 \tag{E13}\label{eq:E13}
\]

The sequence $y_n$ eventually increases to infinity with increments tending to zero since the derivative in $L$ is $1-o(1)$. If the lower limit in \eqref{eq:E2} vanishes, bracket points realizing it by $x_n\le x<x_{n+1}$ and use $W(x_n)\le W(x)$. By \eqref{eq:E13} this gives \eqref{eq:E5}. If the lower limit is positive, $\exp F_\beta(y(x))\le C W(x)$, so Theorem~\ref{suff} applies.

For $0<\beta\le1/3$, $J_3^0\to\infty$ and $1+J_4^0=o(J_3^0)$. By \eqref{eq:E12}, $L-y_n\ge4T(L)$ eventually. Since the integrands decrease and $v_*>0$,
\[
 \begin{aligned}
 &\log\Lambda(n)-3T(y_n)-v_* I_{2\beta}(y_n)\\
 &\quad\ge (6\log^22+7\pi^2/24)u^3J_3^0+o(J_3^0)
             +12uT(L)L^{-\beta}-(v_*-c)J_2^0 .
 \end{aligned}\tag{E14}\label{eq:E14}
\]

The last two terms sum to $12u^2(1-L^{-\beta})/(1-\beta)\ge0$. The cubic coefficient is positive. Thus \eqref{eq:E5} holds even at $v=v_*$ and hence for every $v<v_*$. Theorem~\ref{suff} covers $v>v_*$.

For a strict comparison replace $a$ by $d$. Monotonicity and the exponentially small difference of the exact profile from its power tail give $H_h(x^2)=I_\beta(y(x))+O(1)$. If $3d/\pi<R$, the sufficient exponent is eventually dominated by $\log W$. If $3d/\pi>R$, then $\log\Lambda(n)\sim(3d/\pi) I_\beta(y_n)$. Bracket a sequence approaching the lower limit as before. The strict difference times $I_\beta(y_n)$ diverges, so \eqref{eq:E5} holds. This also covers $R=0,\infty$ in the appropriate direction and proves all assertions about the failure sets.

\subsection{Equivalent rates can have different endpoints}
Keep $W(x)=\exp F_\beta(y(x))$ for large $x$ and $1/3<\beta<1$. With $s_k=\log(e+k)$ and $0<\gamma<\min(\beta,1-\beta)$ put
\[
 h'(k)=s_k^{-\beta}(1+s_k^{-\gamma}) .
\]

This second rate is equivalent to the first and $R$ is unchanged. Its smooth extension at $k=e^s$ satisfies the profile hypotheses. At $d=a$ it gives
\[
 \log\Lambda(n)=3T(L)+3u I_{\beta+\gamma}(L)+O(1+I_{2\beta}(L)).
\]

Since $2\log x_n\le L$ and $I_{\beta+\gamma}$ dominates $1+I_{2\beta}$, \eqref{eq:E5} holds. At $\beta=1$ use $h'(k)=s_k^{-1}(1+1/(1+\log s_k))$. The leading integral gains $u\log(1+\log L)+O(1)$ in $\Theta$, with bounded second integral. Thus the same weight gives opposite endpoint behavior under equivalent rates. Our full lower-limit criterion concerns the exact profile. The case of arbitrary weights for $\beta\le1/3$ remains open.

\section{Finite estimates used for sufficiency}\label{finite}

We now prove Theorem~\ref{suff}. To avoid ambiguity in the finite arguments write $T(x)=\tau(x)=uI_\beta(x)$, $P_a(x)=\tau(x)+c_2I_{2\beta}(x)$, $L=\log N$, $\ell=\log L$, $T=\tau(L)$, $J=I_{2\beta}(L)$ and $E=1+L^{1-3\beta}\ell^{100}$ for large $N$. For $\beta>1/2$ only the first term of $P_a$ is needed. Let $Y_1,\ldots,Y_N$ be nonnegative and square integrable, $D_2=\E\sum_iY_i^2$. For all $1\le i<i+k\le N$, $k\ge2$, impose
\begin{equation}\label{cut}
 |\E F(Y_{1:i})G(Y_{i+k:N})|\le\rho_0(k)\|F(Y_{1:i})\|_2\|G(Y_{i+k:N})\|_2.
\end{equation}
Here the subscripts denote consecutive subvectors. Use square-integrable Borel tests vanishing at zero. The same estimates hold on finite measures.

\begin{lemma}[Counts]\label{counts}
For $\rho_0(k)=a(\log k)^{-\beta}$, $0<\beta\le1/2$, and binary $Y$ with count $K$, uniformly for $0<\epsilon\le\ell^{-30}$,
\[
 \E K^{2+\epsilon}\le \exp\{(1+\epsilon)T+C\ell^6J\}\E K.
\]
\end{lemma}
\begin{lemma}[Quadratic estimate]\label{growth}
For $\rho_0(k)=a(\log k)^{-\beta}$ and $0<\beta\le1$,
\[
 \E\Big(\sum_i Y_i\Big)^2\le D_2
 \begin{cases}
 \exp\{P_a(L)+CE\},&0<\beta\le1/2,\\
 C\exp\{T\},&1/2<\beta\le1.
 \end{cases}
\]
\end{lemma}
\begin{lemma}[Constant cuts]\label{macro}
If $\rho_0(k)=\kappa$ and $\kappa>0$ is sufficiently small, then for length $M$ with $\kappa^2\log M\le(\log(1/\kappa))^{-4}$,
\[
 \E\Big(\sum_i Y_i\Big)^2\le C\exp((\kappa/\pi)\log M) D_2 .
\]
\end{lemma}

The appendix proves these lemmas without using the stationary conclusion. The distinction between an additive constant and a growing error in the exponent matters at $\beta=1/2$. For $1/3<\beta\le1/2$ we have $E=O(1)$. For $0<\beta\le1/3$ we have $E=o(A_\beta(L))$ for both choices allowed above.

\section{Variance per site}\label{var}

Put $\kappa_0(x)=ax^{-\beta}$ for $x\ge1$ and $V_m(U)=\Var\sum_{i=1}^m U_i$, $B_m=\sigma_m^2/m$. We first treat $U=X$ and, uniformly, $U_i=f(X_i)+\xi_i$ for centered $f$ of variance at most one and independent unit-variance centered white noise independent of $X$. Write $R_k=\E U_0 U_k$, $r_x=\tanh(x/2)$ and
\[
 \begin{aligned}
 F_0(r)&=R_0+2\sum_{k\ge1}R_k r^k=(1-r)^2\sum_{m\ge1}V_m(U)r^{m-1},\\
 A(r)&=\|\sum_{j\ge0}r^jU_j\|_2^2=F_0(r)/(1-r^2),\qquad b(x)=\log F_0(r_x).
 \end{aligned}
\]

These identities follow by summing covariances. The variance series gives positivity. Normalize $\sum_{j\ge0}r_x^j U_{-j}$ and $\sum_{j\ge0}r_x^j U_{1+j}$ by $\sqrt{A(r_x)}$ to obtain $U_x^-,U_x^+$. The unnormalized cross covariance equals $F_0'(r_x)/2$, so $\E U_x^-U_x^+=b'(x)$. Shifting the right sum by $d$ to the right costs in $L^2$ at most
\[
 (r_x^{-d}-1)+r_x^{-d}\sqrt{V_d^*/A(r_x)},\qquad V_d^*=\max_{j\le d}V_j(U),
 \tag{C4}\label{eq:C4}
\]
by summing the first $d$ terms by parts into a subconvex combination of partial sums. The shifted covariance is bounded by $\rho(d+1)$, since in the noisy case only the transformed sequence contributes to cross covariance.

For $U=X$, $A(r)$ is the geometric average $\sum(1-r)r^{m-1}V_m$ divided by $1+r$ and tends to infinity. In the noisy family $F_0\ge1$, $1\le R_0\le2$. Taking $x\to\infty$ at fixed $d$, then $d\to\infty$, gives $b'=o(1)$ uniformly. Since $|b'|\le1$ and $b(0)$ is uniformly bounded, $b=o(x)$ and $A(r_x)=e^{x+o(x)}$. Take $d=\lfloor e^{x/4}\rfloor$ and $V_d^*\le d^2 R_0$ to make \eqref{eq:C4} exponentially small. Thus for large $x,m$,
\[
 |b'(x)|\le C_X\kappa_0(x),\qquad
 V_m(U)/m\asymp_X e^{b(\log m)} .
 \tag{C5}\label{eq:C5}
\]

For the second assertion the spectral kernels of $V_m/m$ and $F_m=F_0(r_{\log m})$ are respectively
\[
 D_m(\theta)=m^{-1}|\sum_{j=1}^m e^{ij\theta}|^2,\qquad
 P_m(\theta)=m/[1+(m^2-1)\sin^2(\theta/2)] .
\]

On $[-\pi,\pi]$, $D_m\le C P_m$. On $|\theta|\le1/m$, $D_m\ge cm$, hence $P_{J_0m}\le C J_0 D_m$, and outside $P_{J_0m}\le C P_m/J_0$. Fix an integer $J_0$ with $C/J_0<1/4$. Integrate and use $F_{J_0m}\ge F_m/2$ for large $m$ by $b'=o(1)$. This gives the reverse inequality. Since $x+b(x)$ eventually increases uniformly to infinity, $V_d^*\le C_X d e^{b(\log d)}$.

\lead{The leading constant}
For $U=X$ we claim for large $m$,
\[
 |\log B_m|\le2\tau(\log m)+
 C_X\left[1+\int_1^{\log m}
       (\kappa_0(x)^3+\kappa_0(x)x^{-2/3})\,dx\right].
 \tag{C6}\label{eq:C6}
\]

For the two unnormalized sums at parameters $r,s$ the same-side covariance is $(F_0(r)+F_0(s))/(2(1-rs))$ and the opposite-side one is $(F_0(r)-F_0(s))/(2(r-s))$. Substitution gives
\[
 \E U_x^-U_y^-=
 \frac{\cosh((b(x)-b(y))/2)}{\cosh((x-y)/2)},\qquad
 \E U_x^-U_y^+=
 \frac{\sinh((b(x)-b(y))/2)}{\sinh((x-y)/2)},
\]
with diagonal values by limits. On $[A_0,L]$ use $v_k(x)=\cos(\pi(x^{2/3}-k)/2)\1_{\{|x^{2/3}-k|\le1\}}$ for integers $k\ge0$, so $\sum v_k^2=1$. The centers are $\lambda_k=k^{3/2}$ with widths $O(\lambda_k^{1/3})$. By \eqref{eq:C5} the first kernel differs from $1/\cosh(t/2)$ by at most $C_X\kappa_0(\lambda_k)^2t^2 e^{-|t|/4}$ on one window, $t=x-y$, taking $A_0$ large for $|b'|\le1/2$. Since the main kernel integrates to $2\pi$, each squared norm of $\int v_k U_x^\pm dx$ is at most $(2\pi+C_X\kappa_0(\lambda_k)^2)\int v_k^2$.

Shift the entire right reading in each window by $d_k=\lfloor\exp(\lambda_k-C_*\lambda_k^{1/3})\rfloor$, with $x-\log d_k\ge c\lambda_k^{1/3}$. By \eqref{eq:C5}, $V_{d_k}^*/A(r_x)\le C_X e^{-(x-\log d_k)/2}$. Thus \eqref{eq:C4} costs a summable error even times the squared window width. The shift preserves the norm and its correlation bound can be replaced by $\kappa_0(x)+O(\kappa_0(x)x^{-2/3})$. Summation bounds the absolute double integral of the second kernel weighted by $\sum v_k(x)v_k(y)$ by $2\pi\int_{A_0}^L\kappa_0$ plus the remainder in \eqref{eq:C6}.

For $|t|\le x/2$ the window factor differs from one by at most $Cx^{-2/3}t^2$ by the squared distance of unit vectors. The cross kernel is bounded by $C_X\kappa_0(x)(1+|t|)e^{-|t|/4}$ and linearizing the numerator costs at most $C_X\kappa_0(x)^3(t^2+|t|^3)e^{-|t|/4}$. For $|t|>x/2$ both kernels under comparison are $O(e^{-|t|/4})$ and at fixed $t$ the range of $x$ has length at most $2|t|$. Removal of the windows and linearization therefore fit the remainder. By symmetry the remaining integral is
\[
 \int_0^{L-A_0}\frac{\int_{L-t}^L b-\int_{A_0}^{A_0+t} b}{\sinh(t/2)}dt
       =\pi^2[b(L)-b(A_0)]+O_X(1).
\]

Indeed the endpoint replacement costs $O(t^2)$ in the numerator and $\int_0^\infty t/\sinh(t/2)\,dt=8\sum_{j\ge0}(2j+1)^{-2}=\pi^2$. Use \eqref{eq:C5} with $L=\log m$ to conclude \eqref{eq:C6}. Write $R_V(L)=1+I_{3\beta}(L)$, which bounds the remainder up to a constant since $x^{-\beta-2/3}$ is integrable for $\beta>1/3$ and at most $x^{-3\beta}$ otherwise.

\section{Uniform removal of large observations}\label{tail}

Now $L=\log n$, $\ell=\log L$, $T=\tau(L)$. Put $Z_i=X_i\1_{\{|X_i|>y_n\}}$ and $d_Z=\E Z_0^2$. For the cutoffs specified below we prove
\[
 \sup_{1\le l\le n}V_l(Z)/l=o(B_n).
 \tag{C7}\label{eq:C7}
\]

If $d_Z=0$ the assertion is immediate. When a nonnegative vector is nonzero with probability at most $\delta_0$, tests vanishing at zero satisfy $|\E U|\le\sqrt{\delta_0}\|U\|_2$. Thus adding $\delta_0$ to the maximal correlation bound gives an admissible uncentered coefficient in \eqref{cut}.

\subsection{The range up to one half}
Take $D'=\ell^{80}J$ and $y_n=\sqrt n\,e^{-2T-D'}$. Here $D'=o(T)$ and $y(y_n)=L-4T-2D'$. Taylor expansion gives
\[
 \begin{aligned}
 3\tau(y(y_n))&=3T-12uT L^{-\beta}+O(1+L^{1-3\beta}+D'L^{-\beta}),\\
 J(y(y_n))&=J+O(1+L^{1-3\beta}),\\
 12uT L^{-\beta}-(v_*-c_2)J&=\frac{12u^2(1-L^{-\beta})}{1-\beta}.
 \end{aligned}\tag{C8}\label{eq:C8}
\]

The last identity includes $\beta=1/2$. The errors are $O(E)$. For $\beta>1/3$, integrability in \eqref{eq:C1} and monotonicity yield $d_Z=o(e^{-3T-c_2J})$. For $\beta\le1/3$ use $A_\beta(y(y_n))\sim A_\beta(L)$ and $E=o(A_\beta(L))$ to obtain $d_Z\le C_Xe^{-3T-c_2J-A_\beta(L)/2}$.

Let $s=\lfloor ne^{-3T}\rfloor$, $n'=\lfloor ne^{-5D'}\rfloor$. For $l\le s$ the hit probability is at most $s d_Z/y_n^2\le e^{-T}$. Group successive $|Z_i|$ in sums of a fixed length $b_0\ge2$ chosen beyond the rate threshold, allowing a shorter final group. Group separation $j\ge2$ means physical separation at least $(j-1)b_0+1\ge2j-1$. The resulting improvement over $a(\log j)^{-\beta}$ is at least $c_a L^{-1-\beta}$, absorbing the product of means. Pad the groups to length $s$, with diagonal at most $b_0 l d_Z$. By Lemma~\ref{growth} at $\log s=L-3T+o(1)$,
\[
 l^{-1}\E(\sum_{i=1}^l |Z_i|)^2
  \le C_X d_Z\exp\{T-3uT L^{-\beta}+c_2J+C E\}.
 \tag{C9}\label{eq:C9}
\]

The Taylor error $O(T^2L^{-\beta-1})$ fits $O(E)$.

For $s<l\le n'$ split the sums $U_i$ over consecutive blocks of $s$ absolute tails (possibly a shorter last block) into $U_i^+=U_i\1_{\{U_i>A\}}$ and the remainder $U_i^-$ at $A=y_ne^{T-D'}$. Since $\E |Z_i|\le d_Z/y_n$, the probability of any large block is at most $n'd_Z/(y_n A)\le e^{-D'}$. At separation at least two the large blocks satisfy \eqref{cut} with $\kappa'=a(\log s)^{-\beta}+e^{-D'}$. Apply \eqref{eq:C9} to each block for their total diagonal and pad to $M_0=\lceil n'/s\rceil$.

To apply Lemma~\ref{macro} put
\[
 m_1=\left\lfloor \exp\{(\kappa')^{-2}(\log(1/\kappa'))^{-4}\}\right\rfloor,\quad
 j=\left\lceil\frac{\log M_0}{\log m_1}\right\rceil .
\]

Sum in groups of $m_1$ at the first $j-1$ levels, padding only the incomplete group. A test on parent groups is a test on the original blocks with separation still at least two. Apply the lemma in each group, then use the new diagonal at the next level. Use the actual count at the last level, so $m_1^{j-1}\lceil M_0/m_1^{j-1}\rceil\le2M_0$. The total factor is at most $\exp\{(\kappa'/\pi)\log M_0+Cj\}$ with
\[
 j\le1+C(\kappa')^2 T\ell^4=O(E),\qquad
 (\kappa'/\pi)\log M_0\le3uT L^{-\beta}+O(1+L^{1-3\beta}).
\]

This cancels the negative correction in \eqref{eq:C9}.

Split the small blocks by parity and add them in binary trees. Siblings have physical separation at least $s+1$. At each of $O(T)$ levels the centered variance factor is at most $1+\kappa'$, costing $e^{CJ}$ overall. Use $(U_i^-)^2\le AU_i$ and restore the squared mean to get
\[
 l^{-1}\E(\sum U_i^-)^2\le C e^{CJ+T-D'}d_Z+
 C n'(d_Z/y_n)^2\le C d_Z e^T .
\]

Combining gives $V_l(Z)/l\le C_Xd_Z e^{T+c_2J+CE}$ uniformly up to $n'$.

For $n'<l\le n$ add independent noise to $(Z_i-\E Z_i)/\sqrt{d_Z}$. Apply \eqref{eq:C5} to compare $1+V_l(Z)/(ld_Z)$ with its value at $n'$, at cost $C_X\exp(C_XD'L^{-\beta})$. Since $D'L^{-\beta}=O(E)$, \eqref{eq:C6} and \eqref{eq:C8} give
\[
 \sup_{l\le n}\frac{V_l(Z)}{l B_n}
 \le C_X d_Z\exp\{3T+c_2 J+C_X(E+R_V(L))\}=o(1).
 \tag{C10}\label{eq:C10}
\]

In particular at $\beta=1/2$ we have $D'=\ell^{81}$ and all exponent errors in \eqref{eq:C10} are bounded.

\subsection{Faster decay}
For $\beta>1/2$ fix $0<\delta<\min(\beta-1/2,1/2)$. Put $D'=L^{1/2+\delta}/16$, $y_n=\sqrt n e^{-D'}$, $n'=\lfloor ne^{-5D'}\rfloor$. Then $T=O(L^{1/2-\delta})=o(D')$ and $D'L^{-\beta}=O(1)$. Consequently $\tau(L-2D')=T+O(1)$ and $d_Z=o(e^{-3T})$. Up to $n'$ the hit probability is at most $e^{-3D'}$. Use the same fixed grouping to absorb this error in the strict decrease of the power rate. Lemma~\ref{growth} gives $V_l(Z)/l\le C_X d_Z e^T$. The final comparison with noise costs $O_X(1)$, and \eqref{eq:C6} proves \eqref{eq:C7}.

\section{Truncated block moments and the CLT}\label{truncate}

\subsection{A uniform recursion}
For $2<p=2+\epsilon\le3$ write $M_s(U)=\E|\sum_{i=1}^s U_i|^p$. Use a centered pointwise transform of $X$ and consecutive sums $A,G,B$ of lengths $j,m,j$. Let $\delta_0\in(0,1]$ bound the outer correlation, $q=p/2$, $r=\delta_0^{1/q}$, $V=V_j(U)$, $M=M_j(U)$. We have
\[
 \E |A|^{p-1}|B|\le V^q+rM .
\]

Indeed put $t=\sqrt V+r|A|$, $H=r^{q-1}|A|^{p-1}t^{1-q}\le |A|^q$, with value zero for $t=0$. Multiply $qt^{q-1}|B|\le(q-1)t^q+|B|^q$ by $H$ and use $\E|B|^q\le V^{q/2}\le t^{q-1}\sqrt V$ to get
\[
 q r^{q-1}|A|^{p-1}|B|\le q r^{q-1}\sqrt V |A|^{p-1}
 +(q-1)r^q|A|^p+H(|B|^q-\E|B|^q).
\]

The last term has expectation at most $\delta_0 M$ and $\sqrt V\E|A|^{p-1}\le V^q$. Divide through and use $\delta_0=r^q$. Exchange the blocks for the reverse estimate.

Since $(1+x)^p\le1+7x$ on $[0,1]$, $\E|A+B|^p\le2M+14(V^q+rM)$. Split at $|G|=\delta_0|A+B|$ to obtain
\[
 M_{2j+m}(U)\le2(1+63r)M+112 V^q+8\delta_0^{-3}M_m(U).
\]

Take $j=\lfloor(s-\lfloor s^{1/16}\rfloor)/2\rfloor$ and $m=s-2j$. For large $s$, $s/3\le j\le s/2$ and $s^{1/32}\le m\le2s^{1/16}$. We can use $\delta_0=C_X\kappa_0(\log s)\le1$. Its reciprocal grows at most polynomially in $\log s$. For $U_i=X_i\1_{\{|X_i|\le y\}}-\E[X_i\1_{\{|X_i|\le y\}}]$, $M_m\le m^pM_1$ and $M_1\le C y^\epsilon\E X_0^2$. Hence uniformly in $y,p$,
\[
 M_s(U)\le2(1+C_X\kappa_0(\log s)^{2/p})M_j(U)+C V_j(U)^{p/2}
                   +C_X\sqrt s\,y^\epsilon .
 \tag{C11}\label{eq:C11}
\]

\subsection{Moments at the large block length}
Let $Y_i=X_i-Z_i+\E Z_i$. For a power of two $k$, place $k$ blocks of maximal common length $m$ separated by $\lfloor\sqrt n\rfloor$ unused sites, leaving fewer than $k$ terminal sites. Our choices have $k=n^{o(1)}$ so $m\sim n/k$. We show
\[
 k M_m(Y)/\sigma_n^p\longrightarrow0 .
 \tag{C12}\label{eq:C12}
\]

\lead{For $0<\beta\le1/2$}
Choose $\epsilon=\ell^{-30}$ and $\log k=\ell^{33}+O(1)$. Take $H_1=C_1 T/\epsilon$, $y_0=\sqrt n e^{-H_1}$, $m_0=\lfloor ne^{-3H_1}\rfloor$ with $C_1$ large and fixed. Since $TL^{-\beta}=O(J)$,
\[
 \begin{aligned}
 H_1&=o(L),\qquad \epsilon D'=\ell^{50}J=o(T),\\
 H_1 L^{-\beta}+J\ell^6+R_V(L)+\log(1+H_1)&=o(\epsilon D').
 \end{aligned}\tag{C13}\label{eq:C13}
\]

In particular $1<y_0<y_n$. At $\beta=1/2$, $\epsilon D'=\ell^{51}$ whereas $H_1L^{-\beta}=O(\ell^{30})$.

For $m_0/3\le l\le m_0$, divide $y_0<|X_i|\le y_n$ into $O(1+H_1)$ bands of ratio at most two. A given band is hit with probability at most $l\E X_0^2/y_0^2\le C_X e^{-H_1}$. Reindex each residue class modulo $b_0$ in order, padding to $n$. For a separation $h\ge2$, possible nonzero sites are separated by at least $b_0h$, so the gain $c L^{-1-\beta}$ absorbs the mean product. By Lemma~\ref{counts}, recombining the fixed number of classes, the count $K_b$ for a band of lower endpoint $b$ satisfies
\[
 \E K_b^p\le C_X e^{(p-1)T+C\ell^6J}\E K_b,\qquad
 b^2\E K_b\le l\E[X_0^2\1_{\{|X_0|\text{ in band}\}}].
\]

Its centered sum has moment bounded by $Cb^p\E K_b^p$. Use $b^\epsilon\le y_n^\epsilon$, the total second moment above $y_0$ bounded by $C_X e^{-3T+C H_1L^{-\beta}}$ from \eqref{eq:C1}, and a factor equal to the number of bands to power $p-1$. By \eqref{eq:C13} the combined moment is at most
\[
 l n^{\epsilon/2}\exp\{(p-1)T-3T-2\epsilon T-\epsilon D'+o(\epsilon D')\}
 =l n^{\epsilon/2}e^{-pT-\epsilon D'+o(\epsilon D')}.
\]

For the part truncated at $y_0$ iterate \eqref{eq:C11} to bounded lengths. Add noise to $U/(1+\|X_0\|_2)$ in \eqref{eq:C5} to obtain $V_s(U)\le C_Xs e^{C_XT}$ for $s\le n$. Lengths $s_i$ at depth $i$ satisfy $2^i s_i\le l$ with logarithms separated by at least $\log2$. Thus the sum of $(\log s_i)^{-2\beta/p}$ down to the fixed cutoff is at most $C L^{1-2\beta/p}=O(T)$ since $\epsilon\ell=o(1)$. The cumulative multiplier is at most $2^i e^{C_XT}$. Use $2^i s_i^{p/2}\le l^{p/2}$, $2^i\sqrt{s_i}\le l$ and terminal moment at most $C_X y_0^\epsilon$. Summing $O(L)$ levels gives $e^{C_X'T}(l^{p/2}+ly_0^\epsilon)$ with $C_X'$ independent of $C_1$. Now $(l/n)^{\epsilon/2}\le e^{-3C_1T/2}$ and $(y_0/\sqrt n)^\epsilon=e^{-C_1T}$. Take $C_1$ sufficiently large and combine both parts to obtain
\[
 M_l(Y)\le l n^{\epsilon/2}e^{-pT-\epsilon D'/2}.
 \tag{C14}\label{eq:C14}
\]

Iterate \eqref{eq:C11} from $s_0=m$ to the first $s_i\le m_0$, in $[m_0/3,m_0]$. This takes $O(H_1)$ steps with multiplier at most $2^i e^{C_XH_1L^{-\beta}}$. After normalization by $k/\sigma_n^p$, the terminal term costs $e^{-\epsilon D'/2+o(\epsilon D')}$ by $k2^is_i\le n$, \eqref{eq:C6}, \eqref{eq:C13} and \eqref{eq:C14}. The middle gaps cost $e^{-L/2+o(L)}$ by $k2^i\sqrt{s_i}\le n/\sqrt{s_i}$. For the variance terms compare the same $b$ for $X$ throughout $[m_0/3,n]$ by \eqref{eq:C5}, then use \eqref{eq:C7} to get
\[
 V_s(Y)\le 2V_s(X)+2V_s(Z)\le C_X s B_n(n/s)^{\epsilon/16}.
\]

Here $C_X L^{-\beta}=o(\epsilon)$, so each multiplier is at most $2^{1+\epsilon/16}$. At step $i$ use $s=s_{i+1}\le n/(k2^i)$ to bound the sum of variance contributions by
\[
 C_X k^{-\epsilon/2+p\epsilon/32}
     \sum_{i\ge0}2^{-i(\epsilon/2-p\epsilon/32-\epsilon/16)}
 \le C_X\epsilon^{-1} k^{-\epsilon/2+p\epsilon/32}=o(1).
\]

Indeed $\epsilon\log k\sim\ell^3$. This proves \eqref{eq:C12}.

\lead{For $1/2<\beta\le1$}
Use $p=2+2\delta<3$ fixed, $L\le k<2L$. Iterate to bounded lengths. At depth $i$ the multiplier is at most $2^ie^{\Phi}$, where by separation of logarithmic lengths and the power envelope,
\[
 \Phi=C_X L^{1-(1+2\delta)/p}=o(D').
\]

Use \eqref{eq:C6}, $k2^is_i\le n$ and $\sum s_i^{-1/2}=O(1)$ by geometric growth in reverse. The terminal and middle-gap terms after normalization cost at most $C_Xe^{\Phi+pT-\epsilon D'}=o(1)$. For $s=s_{i+1}\ge ne^{-D'}$, \eqref{eq:C5}, $D'L^{-\beta}=O(1)$ and \eqref{eq:C7} give $V_s(Y)\le C_XsB_n$. Each extra factor along this path is $1+o(1)$ uniformly, so the contribution is summable using $C_X(k2^i)^{-\epsilon/4}$. At smaller $s$, use \eqref{eq:C6} and \eqref{eq:C7} for $V_s(Y)\le C_Xs e^{2T}$. Each contribution is at most $C_X(n/s)^{-\epsilon/2} e^{\Phi+2pT}$. Since $\log(n/s)>D'$, half the negative power absorbs the exponential and the rest is summable. This proves \eqref{eq:C12} in the faster case.

\subsection{Returning to the original sum}
The sum of the $L^2$ norms of the gaps and remainder is at most $C_X k n^{1/4}\exp(O_X(T+R_V(L)))=o(\sigma_n)$ by \eqref{eq:C6}. Put $\rho_g=\rho(\lfloor\sqrt n\rfloor)$, so $\rho_g\log k=o(1)$. Combine the original retained blocks in a binary tree. The variance of each sum lies between $1\pm\rho_g$ times the sum of sibling variances. Hence every level has total variance asymptotic to $\sigma_n^2$ uniformly, in particular $k\sigma_m^2/\sigma_n^2\to1$.

For fixed real $t$, the error in replacing the characteristic function of a sibling sum $A+B$ by the product at argument $t/\sigma_n$ is bounded by $C_t\rho_g(\Var A+\Var B)/\sigma_n^2$, by applying maximal correlation to the real and imaginary parts and $|e^{ix}-1|\le|x|$. All other factors have modulus at most one. The total replacement error is $O_t(\rho_g\log k)=o(1)$. We may therefore use independent copies of the original length $m$ blocks. Their centered tails have total variance $o(\sigma_n^2)$ by \eqref{eq:C7}. The independent truncated blocks have total variance asymptotic to $\sigma_n^2$ and their Lindeberg ratio at any threshold $\tau_0\sigma_n$ is at most $\tau_0^{-\epsilon} kM_m(Y)/\sigma_n^p=o(1)$, even for $\epsilon\downarrow0$. The independent array CLT and the preceding replacements prove Theorem~\ref{suff}.

\appendix
\section{From physical distances to retained gaps}\label{distance}

This appendix gives the parameter extensions needed by Lemmas~\ref{counts}--\ref{macro}. We follow the method of \cite[Sections 6--11]{zhang} and reuse some of its formulas and arguments with the same notation. We prove the necessary comparisons below, including a fixed-time argument for the exceptional positions. The estimates in that paper were stated in a narrower range. All finite-vector estimates here concern \eqref{cut}.

\subsection{A preliminary fourth moment}
List the positive coordinates in order as points with masses given by their values. Write $K$ for their count, $W_0$ for their sum, $d_i$ for the physical distance between points $i,i+1$. Use $\tau=T$ in the power cases and $\tau(x)=\chi x$, $\chi=\kappa/\pi$, for constant cuts. On a deterministic interval of $m$ sites, for any selection by binary functions preserving zero,
\begin{equation}\label{four}
 \E K^4\le Ce^{C\tau(\log m)}\PP(K>0).
\end{equation}
For completeness, restrict first to a residue class modulo a large fixed dyadic $d_*$ without changing physical indices. For a large fixed $b$ put $c(d)=\min(1,\exp(b[\tau(\log d)-\tau(\log m)]))$, $c_i=c(d_i)$ and $c_0=c_K=1$. For prefix and suffix readings $F_i,G_i$ through point $i$ use the nearest readings on the two sides of cuts of separation $D/8$ at dyadic $D\ge d_*$. Weight each by $\sqrt{c(j+1)-c(j)}$ at distance $D/4\le j<2D$ from its boundary and zero otherwise. Divide by the cut bound and sum. For $D\le d_i<2D$ keep $D/4\le j\le D/2$ on the left. Both distances are in the support and at least $d_i/8$. Take $b\tau'(\log(d_*/8))\le1$ by increasing $d_*$ or decreasing $\kappa$. Then each squared weight is at least $c' b\tau'(\log d_i)c_i/D$ by differentiation, whereas the cut coefficient is at most $C\tau'(\log d_i)$. On the norm side each distance occurs at most four times and the differences telescope until the next point. Thus
\begin{equation}\label{roughcut}
 \E\sum_{i<K} c_i F_iG_{i+1}\le
 \frac{C}{b}\Big(\E\sum_{i=1}^K c_i F_i^2\ \E\sum_{i=1}^K c_{i-1}G_i^2\Big)^{1/2}
\end{equation}
Take $F_i=(1+\sum_{1\le j<i}c_j)^{3/2}$, $G_i=(1+\sum_{i\le j<K}c_j)^{3/2}$ and $J_0=\1_{\{K>0\}}+\sum_{i<K}c_i$. On the successive subintervals of lengths $c_i$ of $[0,J_0-1]$ their product $F_iG_{i+1}$ dominates $v^{3/2}(J_0-1-v)^{3/2}$. Thus the left side dominates $\mathrm B(5/2,5/2)\E(J_0-1)_+^4$ while each square sum is at most $\E J_0^4$. Absorb on $J_0\ge2$ by choosing $b$ large. Use $K\le e^{b\tau(\log m)}J_0$ and convexity over the fixed number of residue classes.

For integer $j$ let $K_j$ count masses in $[2^j,2^{j+1})$ and put $e_j=2^{2j}\E K_j$. By \eqref{four}, $\E K_j^z\le C e^{C\tau(\log m)}\E K_j$ for $1\le z\le4$. For $j\ge k$ apply H\"older with powers $4/3$ on the higher level and $4$ on the lower one. This gives
\begin{equation}\label{far}
 2^{j+k}\E K_j K_k\le C e^{C\tau(\log m)}2^{-(j-k)/2} e_j^{3/4}e_k^{1/4}.
\end{equation}
At each fixed difference $j-k$, H\"older bounds $\sum_j e_j^{3/4}e_k^{1/4}$ by $\sum_j e_j\le D_2$. Summing the geometric factor and using $W_0\le2\sum_j2^j K_j$ gives $\E W_0^2\le C e^{C\tau(\log m)}D_2$. In a band of $w$ consecutive levels we also have
\begin{equation}\label{bandrough}
 \E K W_0^2\le C e^{Cw+C\tau(\log m)}D_2
\end{equation}
since the masses lie between $v$ and $2^w v$ for some $v>0$, $K W_0^2\le2^{2w}v^2 K^3$ and $v^2\E K\le D_2$.

\subsection{Four uses of one retention rule}

At time $t$ let $x=x(t)$ be the inverse clock and $v=t-\tau(\log d)$ the age of a gap of length $d$. Given the original pattern and a common random function, retain the boundaries independently with probabilities $c_t(d)$ and merge masses across the other boundaries. We first define an uncapped function on $0<v<1$ by
\begin{equation}\label{pert}
 Y_\xi(v)=\int_0^v\frac{w^4}{(1-w)^2}\dd w+
 \epsilon_*\sum_{k\ge4}2^k\xi_k\psi\left(\log_2(1/(1-v))-k\right).
\end{equation}
Take a smooth nonnegative $\psi$ supported on $[-1,1]$ and bounded below by a positive constant on $[-1/2,1/2]$. The independent uniforms $\xi_k$ on $[0,1]$ are shared by all gaps. Use $\epsilon_*=0$ for counts and a sufficiently small fixed $\epsilon_*>0$ for all three quadratic rules. At most three supports meet. On support $k$ the derivatives of orders $j=0,1,2,3$ of the perturbation term are $O(\epsilon_*2^{(j+1)k})$. The integral and its first two derivatives there are comparable to $2^k,2^{2k},2^{3k}$, respectively. Thus $Y_\xi$ is increasing and strictly convex. For $B\ge1$ continue along the tangent at the unique $v_B$ where $Y_\xi'=B$. Extend by zero for $v\le0$. Denote the resulting function by $Y$ and write
\[
 h=Y',\qquad C(v)=e^{-Y(v)},\qquad f_0(v)=h(v)C(v).
\]
For fixed cap $-C'=f_0$ is a probability density. Above rate one we have $h\asymp\min((1+Y)^2,B)$ and $|h'|\le Ch^{3/2}$ almost everywhere. In all cases $x=x(t)$ denotes the inverse of $\tau$, $\chi=\tau'(x)$ and $v=t-\tau(\log d)$. Use the following four rules.

\lead{Shifted quadratic rule, $0<\beta\le1/2$}
Take $t\ge t_0$ large, $l=\log x$, $B=x^\beta/l^6$, $H=x^\nu$ and $c_t(d)=\max(C(v),e^{-H})$. Choose $1-\beta<\nu_1<\nu_2<\nu<1$. Partition the amplitude levels into bands of width $w=2^{\lfloor\nu_2\log_2 x\rfloor}$ with a uniform integer shift modulo $w$. Sum the energies over bands and average before taking any logarithm. We may instead keep one fixed band of width at most $w$.

\lead{Counts, $0<\beta\le1/2$}
Use no perturbation and unit masses. Fix $1-\beta<\theta<1$, put $x_0=L^\theta$, and take $\tau(x_0)\le t\le T+2+C_0T/B(T)$ with $B=x^\beta/\ell^6$, $c_t(d)=C(v)$, $H=T\ell$. There is no floor in this case. $C_0$ is large and fixed.

\lead{Fast quadratic rule, $1/2<\beta\le1$}
Choose $1<\theta_1<\theta_2<\theta_3<\theta_4<\beta/(1-\beta)$, with no upper restriction at $\beta=1$. Take $l=\log(2+t)$, $B=t^{\theta_4}$, $H=t^{\theta_3}$, $c_t(d)=\max(C(v),e^{-H})$, $w=2^{\lfloor\theta_2\log_2 t\rfloor}$, and average the shifted bands as above.

\lead{Constant quadratic rule}
Let $T_0=\chi\log M$. Bounded $T_0$ follows from \eqref{far}. Otherwise take $2\le t\le T_0+2$, $B=C_0(1+T_0)$, $l=\log(2+B)$, $H=\infty$, $c_t(d)=C(v)$. Choose $w=\lceil C_1(1+T_0)\rceil$ with $C_1$ large, then choose $C_0$ sufficiently large relative to $C_1$. Average over the shift of these bands. Lemma~\ref{macro} gives $\chi B l^2=o(1)$ uniformly.

\lead{Rates and exceptions}
Call $Y(v)>H$ the tail. Off it an active gap ($v>0$) satisfies $v\le1+H/B$ for finite $H$. For the first two rules $H/(Bt)$ is $O(x^{\nu-1}l^6)$ and $O(L^{1-\beta-\theta}\ell^7)$ respectively. Hence $\log d\sim x$. In the fast rule $v\le2$ and $\log d\asymp x$ by the explicit inverse, including $\beta=1$. In particular $\tau'(\log d)\le C\chi$ on all three active ranges. On the increasing part of the cap the tangency terms cancel on differentiation, so off the tail the actual deletion rate is
\begin{equation}\label{actual}
 -\partial_t\log c_t(d)=h(v)+B'(t)(v-v_B)_+ .
\end{equation}
For the first two rules $B'/B=O(1/t)$ and $(1+H/B)/(t\chi B)=o(1)$ since $\chi B$ is a constant times $l^{-6}$ or $\ell^{-6}$ and the previous bounds decay polynomially. Thus the correction is $o(\chi)h^2\1_{\{h=B\}}$. For the fast rule it is $O(h/t)\1_{\{h=B\}}$ and $\chi B$ decays at least polynomially in $t$. On the floor the rate is $H'$. Time differentiation is with bands fixed, on the finite product of conditional Bernoulli laws. The probabilities are locally absolutely continuous. At finite length the squared total mass times a locally bounded constant dominates the quadratic derivatives, and counts are bounded.

\subsection{The physical test}
A left reading uses the original prefix through the left point and internal gap decisions, with the analogous suffix on the right. A reading cannot use the existence of a point on the opposite side. Test after fixing independent site labels and common perturbations and then average. A retained gap is an internal cut of the merged chain. Use the same letters for its distances and ages. At the two real ends allow the nonempty side only.

Set $\alpha=c_*\chi$ with $c_*=2\log2$ for the shifted rule, zero otherwise. Take $b_i=h(v_i)$ on internal cuts except for the tail, ages $v_i<3\chi$ in the shifted case or $\log d_i<1/(2\chi)$ in the constant case, where $b_i=0$. Also set $b_i=0$ off the internal cuts. Keep the full norm contributions. Put
\[
 \cK_i(\dd w)=\frac{\ind_{\{w\ge v_i\}}f_0(w-\alpha)\dd w}{c_t(d_i)},\qquad
 k_i=\max(1,C(v_i-\alpha)/c_t(d_i)).
\]
At an exterior end use the full density $f_0(w-\alpha)$ and $k_i=1$. At internal cuts $1\le k_i\le e^{\alpha h(v_i)}$ by convexity of $Y$ and $c_t(d_i)\ge C(v_i)$. There are coefficients $\gamma_i$, common to all tests, such that for any nonnegative measurable one-sided readings $U_i,V_i$ with finite squared norms,
\begin{equation}\label{testF}
 \E\sum_{\rm internal}\gamma_i U_iV_i
 \le\Big(\E\sum_{\rm left} k_i U_i^2\Big)^{1/2}
     \Big(\E\sum_{\rm right} k_i V_i^2\Big)^{1/2}.
\end{equation}
The left norm includes the right end and conversely. For nonnegative readings $U_i(w),V_i(w)$ nondecreasing in $w$ at fixed history, evaluate them at $v_i$ on the product side and use $\cK_i(U_i^2),\cK_i(V_i^2)$ for the norm terms. We can take $c b_i\le\gamma_i\le b_i$. In the unshifted rules
\begin{equation}\label{unshift}
 b_i-\gamma_i\le C b_i(\omega_0+\chi b_i),\qquad
 \omega_0=\begin{cases}x^{-2/3}\log^2x&\text{counts or fast},\\
 (1+T_0)^{-3}&\text{constant}.\end{cases}
\end{equation}
In the shifted rule take $H_*=l^6$ and $E_0=l^{45}(x^{-2/3}+\chi^2+\chi/t)$. Then
\begin{equation}\label{shiftbound}
 b_i-\gamma_i\le C E_0+C\chi b_i^2\ind_{\{b_i>H_*\}}.
\end{equation}

\begin{proof}
For integer $n\ge0$ let
\[
 \nu_n(dy)=\1_{\{n\le y\le n+1,\ y>y_*\}}
 f_0(t-\tau(\log y)-\alpha)\tau'(\log y)\,dy/y,\qquad w_n^2=\int\nu_n .
\]
Use $y_*=e$ and $\omega_k(n)=v_k(\log n)$ for $n\ge1$ as in Section~\ref{var}, taking the unit vector at zero for $n=0$. Use separations $H_k=\max(2,\lfloor\exp((k-3)_+^{3/2})\rfloor)$. For constant cuts take $y_*=1$, one window identically one and $H_k=2$.

At the last point at or before the left boundary, at offset $n$, use the reading
$\omega_k(n)(\int U(t-\tau(\log y))^2\nu_n(dy))^{1/2}$
on the prefix as if it ended a block. Read zero if absent. Reflect on the right. Mark each gap by its left endpoint's independent uniform label. Apply \eqref{cut}, divide by $\rho_0(H_k)$, sum over cuts and windows and apply Cauchy--Schwarz. For consecutive points the two histories omit the crossing label. Conditional on the original pattern and perturbation one may insert the retention indicator divided by $c_t(d)$ at that gap, also in a single norm looking towards the gap. In the squares $0\le n<d$, so $\sum_k\omega_k(n)^2=1$ and substitution $w=t-\tau(\log y)$ give the stated kernels, extended to the whole range at real ends. In the product retain consecutive points. Their two cells end by $d$ and hence their parameters are at least $v_i$. Monotonicity gives the claimed product if
\begin{equation}\label{physical}
 c_t(d)\gamma_i\le
 \sum_k \rho_0(H_k)^{-1}\sum_{n+n'=d-H_k}
       \omega_k(n)\omega_k(n')w_n w_{n'} .
\end{equation}
Take the minimum of $b_i$ and the right side divided by $c_t(d)$. This choice works for all radii. Only $b_i>0$ needs analysis, so $c_t(d)=C(v)$.

\lead{Quadrature}
For the power clocks write $X=\log d\asymp x$ and retain $s=n/d$ in $[x^{-8},1-x^{-8}]$. On a contributing window $\log H_k=X+O(x^{1/3})$ and $H_k/d\le e^{-c x^{1/3}}$. Replacing $d-n-H_k$ by $d-n$ in the window costs $O(e^{-c'x^{1/3}})$. The window inner product loses at most $Cx^{-2/3}\log^2(s/(1-s))$ by the half squared distance of unit vectors. With $\delta(y)=\tau(X)-\tau(\log y)$, the product $w_n w_{n'}/C(v)$ is at least
\[
 \frac{\tau'(X)}{\sqrt{(n+1)(n'+1)}}\,
 \inf_{y,y'}\frac{\sqrt{f_0(v+\delta(y)-\alpha)f_0(v+\delta(y')-\alpha)}}{C(v)}
\]
over the two cells for $n'=d-n-H_k$. The geometric factor without $\tau'(X)$ is at least $(1-Cx^8/d)/(d\sqrt{s(1-s)})$. The log ratios $\log(y/d),\log(y'/d)$ differ from $\log s,\log(1-s)$ by at most $Cx^8(H_k+1)/d$. As $\tau'(X)/\rho_0(H_k)=\pi^{-1}(1+O(x^{-2/3}))$, the sum is bounded below by the corresponding arcsine quadrature with the errors just given. We bound the infimum before quadrature. For constant cuts use the same calculation with $1+T_0$ in place of $x$ in the trimming and mesh errors, with exact ratio $1/\pi$ and no windows. The retained range has $X\ge1/(2\chi)$ in that case. The mesh errors for fixed powers of the logarithms are $O(x^C/d)$ or $O((1+T_0)^C/d)$ by differentiation.

For $\alpha=0$, the increments are nonnegative and bounded by $C\chi(1+|\log s|)$ and $C\chi(1+|\log(1-s)|)$. Where $h\ge1$, $h^{-1/2}$ is Lipschitz and $\chi\sqrt B$ times the log of the inverse cutoff tends to zero. Thus $h$ increases by at most a constant factor along the increments. Near zero $f_0$ increases on a fixed right neighborhood and on the remaining compact range $h$ is bounded below. By monotonicity of $h$ and $1-e^{-u}\le u$ the infimum is at least
\[
 b_i[1-C\chi b_i(2+|\log s|+|\log(1-s)|)] .
\]
Use its positive part if needed. The omitted arcsine mass is at most $Cx^{-4}$ or $C(1+T_0)^{-4}$ and the first two absolute logarithmic moments are finite. This proves \eqref{unshift} and the lower bound since $\chi B=o(1)$.

For the shifted case, if $0<b_i\le H_*$ then $v\ge3\chi$, $v<1$ and $X=x(1+O(1/t))$. The shifts from $v$ are $\chi(-\log s-c_*)$ and $\chi(-\log(1-s)-c_*)$ up to $O(\chi\log^2x/t)$ by the logarithmic derivative of $\tau'$. Within $C\chi\log x$ of $v$, the normalized square root $\sqrt{f_0(w)/C(v)}$ has Lipschitz first derivative and its first two derivatives are bounded almost everywhere by $C(1+H_*)^3$. Indeed $|h'|\le Ch^{3/2}$ and $|h''|\le Ch^2$ above rate one before the cap, $\chi\sqrt{H_*}\log x=o(1)$ and $H_*/B\to0$. Near zero use $\sqrt{h(w)}=(w_+)^2/(1-w_+)$. Expand the product about $v$. The constant term is $b_i$. The linear terms integrate to zero on the full interval since the arcsine mean of $-\log s$ is $2\log2$ by $s=\sin^2 v$ and the double-angle formula. The missing logarithmic moments are $O(x^{-4}\log x)$. All errors together cost
$C(1+H_*)^6 l^4(x^{-2/3}+\chi^2+\chi/t)\le CE_0$.
On the middle third the lower bound $c b_i$ follows separately using $v-\alpha\ge(1-c_*/3)v$ near zero and the derivative bounds elsewhere.

For $b_i>H_*$ a backward shift of at most $\alpha$ reduces $h$ by a relative $O(\chi\sqrt{b_i})$. Positive increments are covered as above. The integrated loss is at most $C\chi b_i^2$ since $x^{-2/3}\log^2x=o(\chi)$ here. The middle third again gives a uniform lower bound. This proves \eqref{shiftbound}.
\end{proof}

\section{Radius comparison and exceptional cuts}\label{radius}

We now compare radii for the independently retained gaps. Section~\ref{continuous} uses the same argument with two cuts on a continuous axis. Write $m_1,\ldots,m_J$ for the merged masses and extend by zero on $\Z$. Cut $i$ follows mass $i$. Thus $1\le i<J$ labels an internal cut and $0,J$ are the two real ends. An empty chain contributes zero to every sum. For $R=e^r\ge1$ and $z=e^{-1/R}$ let
\[
 P_i=\sum_{j\le i}z^{i-j}m_j,\quad Q_i=\sum_{j>i} z^{j-i-1}m_j,\qquad
 S_i=P_i+Q_i,\quad D_i=P_i-Q_i .
\]
In $P_{i,j},Q_{i,j}$ replace $z$ by $z^j$. Take $p=2$ for quadratic estimates and $p=2+\epsilon$ for counts, with $\epsilon$ as in Lemma~\ref{counts}. Put $q=p/2$ and $c_p=(p-2)/2$, abbreviated to $b'$ here and in Section~\ref{momproof}. Define
\begin{align*}
 M_p&=\tfrac12\E\sum_{\Z}(P_i^p+Q_i^p),&
 Z&=\E\sum_{\Z}S_i^{2b'}D_i^2,\qquad \Lambda=Z/M_p,\\
 \Gamma(U)&=M_p^{-1}\E\sum_{\rm internal}\gamma_i(P_i Q_i)^q U_i,&
 \Delta&=(2M_p)^{-1}\E\sum_{\Z} k_i(P_i^p+Q_i^p)-\Gamma(1).
\end{align*}
Use $k_i=1$ and $\gamma_i=0$ outside the internal cuts. Set $S_i^0=1$ and take ratios with zero denominator to be zero. Normalized estimates are for positive expected diagonal energy. If this energy vanishes all unnormalized sums vanish. When using the shifted partition, sum over the bands and average over the uniform shift inside $\E$, before forming ratios or taking logarithms. For a single fixed band, $D_2$ refers to the vector restricted to that band. The indices in a one-sided reading are relative to its cut, so the opposite end need not be known. Applying \eqref{testF} to $P_i^q,Q_i^q$ and bounding the geometric mean by the arithmetic mean gives $0\le\Delta\le C$ since $k_i\le e^{\alpha B}$. For $p=2$ put
\[
 \cD=\E\sum_{j,k}m_jm_k z^{|j-k|},\qquad \eta=-\partial_r\log(\cD/R).
\]
For a separation $d=k-j>0$, the product $m_jm_k$ contributes $d z^{d-1}m_jm_k$ to $\sum_iP_iQ_i$, while $\partial_r z^d=(d/R)z^d$. Summing the geometric tails in each square gives
\begin{equation}\label{geo}
 M_2=\cD/(1-z^2),\qquad M_2^{-1}\E\sum_iP_i Q_i=R\sinh(1/R)(1-\eta).
\end{equation}
By $2P_iQ_i\le P_i^2+Q_i^2$ the ratio on the left in the second identity belongs to $[0,1]$. Since $R\sinh(1/R)\ge1$, we have $0\le\eta\le1$ and
\[
 0\le 2\eta-\Lambda=2(R\sinh(1/R)-1)(1-\eta)\le C/R^2.
\]
A tilde denotes convolution in $r$ with $e^{-|v|/10}/20$. Extend $\Delta,\eta,\Lambda$ by zero for $r<0$. We establish
\begin{lemma}\label{radlem}
For quadratic rules put $l_r=\min(l,2+r)$. At centers $0\le r\le2t$ in the two rules with floors, and all $r\ge0$ for constant cuts,
\begin{equation}\label{radq}
 \wt\eta(r)\le C l_r^2\wt\Delta(r)+C(e^{-cr}+E_t)
\end{equation}
where $E_t=e^{-ct}$ with a floor and $E_t=e^{-cB}$ for constant cuts. For counts at $r_*=A\ell$ with $A$ sufficiently large,
\begin{equation}\label{radp}
 \wt\Lambda(r_*)\le C\ell^2\wt\Delta(r_*)+CL^{-10}.
\end{equation}
\end{lemma}

\subsection{Estimates independent of the radius lemma}
For either floor the logarithmic slope of $c_t(d)$ in $d$ is between zero and $C\chi B\le1/4$ by the active-range comparisons. Thus $c_t(d)\ge\min(1,d/e^x)$. For $d_1\le d_2$,
\[
 c_t(d_1+d_2)-c_t(d_2)\le c_t(d_2)d_1/(4d_2)\le c_t(d_1)/4.
\]
For $a_z(d)=1-(1-z)c_t(d)$ it follows that $a_z(d_1)a_z(d_2)\le a_z(d_1+d_2)$ since $a_z\ge e^{-1}$. The conditional mean damping of a pair is the product of $a_z$ over intervening gaps. Thus inserting points can only decrease this conditional weight.

In a band use deterministic physical cells of length $\lceil e^x\rceil$. Number the nonempty cells and write $K_j,W_j$ for their counts and masses. Points in cells with index difference two span at least $e^x$ sites, so the intervening probabilities sum to at least one. On disjoint successive paths this gives a lower bound $\lfloor|j-k|/2\rfloor$ between cells $j,k$. Force retention after a point of cell $j$. Both geometric readings at this cut have conditional $L^2$ norms at most $S_j'=C\sum_k e^{-c|j-k|/R} W_k$. Indeed for each source average squared damping by using $z^2$ in $a_z$ and take square roots, losing at most $e$ for a missing factor. If the band starts at amplitude $v$, H\"older and Young give
\[
 \E\sum_j K_j(S_j')^2\le C R^2 2^{2w}v^2\E\sum_j K_j^3
          \le C R^2 e^{Cw+Ct}D_2
\]
by restoring empty cells before \eqref{four}. Multiply by the tail retention probability $e^{-H}$. As $w+t=o(H)$ and $M_2\ge D_2$, even with polynomial rate factors the normalized cost is $O(e^{-cH})$ for $r\le H/16$. This includes the derivative of the floor. For counts $M_p\ge\E K$, and a forced square is at most $K^p$, so \eqref{four} gives tail cost $O(e^{-T})$ even with polynomial factors. For constant cuts the excluded distances have age above $3/2$ and $c_t(d)\le e^{-B/2}$. The cost is at most $C(1+B)e^{-B/2}\E K W_0^2/D_2=O(e^{-cB})$ by \eqref{bandrough}. Denote these three pointwise errors by $E_{\rm cut}$, respectively. These estimates use no stability assertion.

\subsection{Analytic comparison at fixed time}
We give the analytic details from \cite[Sections 7.2--7.4]{zhang} for clarity. These steps concern the masses of a finite chain at a fixed time. The frequency parameter $H$ in this subsection is independent of the floor height, and $\theta_1$ in the summation argument is a local small parameter. We use zero extension for $\cH$ below $r=0$.

For the proof of Lemma~\ref{radlem} use $\|A\|^2=\E\sum_i |A_i|^2$. We have
\begin{equation}\label{SD}
 z\le S_{i+1}/S_i\le z^{-1},\qquad S_{i+1}-S_i=-\frac{1-z}{1+z}(D_i+D_{i+1})
\end{equation}
on nonempty chains, by $P_{i+1}=zP_i+m_{i+1}$ and $Q_i=zQ_{i+1}+m_{i+1}$. We use auxiliary masses $\mu_j=m_j S_j^{b'}$ only for Fourier estimates. They need not be readable at a cut. Primes on sums denote the radius $R'=Re^v\ge1$, $|v|\le H$ for fixed $H$. Write $z'=e^{-1/R'}$, $A_1=(1-z)/(1-z')$. We claim
\begin{align}
 \|P'(\mu)-S^{b'}P'\|+\|Q'(\mu)-S^{b'}Q'\|&\le C_H b'\sqrt Z,\label{comm}\\
 \|S^{b'}(P'-A_1P)\|+\|S^{b'}(Q'-A_1Q)\|&\le C_H\sqrt Z .\label{osc}
\end{align}
At equal radii, summation by parts gives
\[
 P_i(\mu)-S_i^{b'}P_i=\sum_{j<i}z^{i-j}P_j(S_j^{b'}-S_{j+1}^{b'}).
\]
For $Q$ the analogous expression is $\sum_{j\ge i}z^{j-i}Q_j(S_{j+1}^{b'}-S_j^{b'})$. By \eqref{SD} each difference of powers times $S_j$ is bounded by $C b' R^{-1} S_j^{b'}(|D_j|+|D_{j+1}|)$. Young's inequality gives \eqref{comm} at equal radii.

For a change of radius the convolution taking $P$ to $P'$ has coefficients $1$ at zero and $(z'-z)(z')^{k-1}$ at $k\ge1$, of total sum $A_1$. For $Q$ reverse the direction. With $w=|k|/R$, telescoping \eqref{SD} gives
\begin{align*}
 \|S_i^{b'}(S_{i+k}-S_i)\|&\le Cw e^{b'w}\sqrt Z,&
 \|S_i^{b'}D_{i+k}\|&\le e^{b'w}\sqrt Z,\\
 \|(S_{i+k}^{b'}-S_i^{b'})S_{i+k}\|&\le C b'(1+w)w e^{b'w}\sqrt Z .
\end{align*}
For the last bound use $|1-y^{b'}|\le b'|\log y|\max(1,y^{b'})$ and $|\log y|\le C(1+w)|1-y|$ on $[e^{-w},e^w]$. Telescope with the larger of the two endpoint weights. The absolute kernel off zero is at most $C_H R^{-1}\exp(-e^{-H}|k|/R)$. For $b'<e^{-H}/4$ these estimates are summable against it. To obtain \eqref{comm}, convolve the equal-radius estimate and use the last translation bound for the change of weight. For \eqref{osc} subtract the kernel sum times the original reading and use the first two bounds with $2P=S+D$, $2Q=S-D$. In particular,
\begin{equation}\label{prime}
 \|D'(\mu)\|\le A_1^{-b'}\sqrt{Z'}+C_H b'\sqrt Z.
\end{equation}
Indeed \eqref{comm} first gives $\|S^{b'}D'\|+C_H b'\sqrt Z$ as an upper bound. Where $S'\ge A_1 S$ the change of weight is immediate. Elsewhere apply $y(1-y^{b'})\le b'(1-y)$ with $y=S'/(A_1S)$ and use $|D'|\le S'$ to bound the excess by $C_H b' S^{b'}|A_1S-S'|$. Now apply \eqref{osc}.

Write $y_i=i/R$ for a cut coordinate, reserving $v_i$ for a gap age. Introduce the smooth observations
\[
 f(v)=\ind_{\{v\ge0\}}e^{-v}(1-e^{-v})^6,\quad
 F(v)=\sum_jm_j f(v-y_j),\quad G(v)=\sum_j m_j f(y_{j-1}-v).
\]
Define $\cH=(R/M_p)\E\int S_{\lfloor Rv\rfloor}^{2b'}|F''(v)|^2\dd v$. Write $a_j=(-1)^{j-1}\binom6{j-1}$ for $1\le j\le7$. On the cell $y_i\le v\le y_{i+1}$,
\[
 F''(v)=\sum_{j=1}^7 a_j j^2 e^{-j(v-y_i)}P_{i,j}.
\]
The endpoint convention is immaterial since $f$ vanishes to order six at zero. For $R\ge7$, applying \eqref{comm} at the seven radii $R/j$ and integrating over each cell of length $1/R$ gives
\[
 R\E\int|F''(\mu;v)|^2\dd v\le2M_p\cH+C(b')^2 Z.
\]
The discrete Fourier multiplier of $D(\mu)$ has modulus $(1+z)|1-e^{i\xi}|/|1-ze^{i\xi}|^2$ for $|\xi|\le\pi$. Its denominator is $(1-z)^2+2z(1-\cos\xi)\asymp R^{-2}+\xi^2$. Fix $H\ge\log 7$ and take $R\ge e^H$. For $R|\xi|\le e^{-H}$ the modulus is bounded by $Ce^{-2H}$ times that at $Re^H$. For $R|\xi|\ge e^H$ it is at most $C$ times that at $Re^{-H}$. On the intervening annulus the squared modulus is bounded by $C_H R^2|R\xi|^4|\widehat f(R\xi)|^2$. Indeed substituting $u=e^{-v}$ gives $\widehat f(y)=6!/\prod_{j=1}^7(j+iy)$, which has no real zeros.

Put $M_\mu(\xi)=\sum_j\mu_j e^{-ij\xi}$. The transform of $F(\mu;\cdot)$ at $s$ equals $\widehat f(s)M_\mu(s/R)$. Plancherel and the substitution $s=R\xi$ give
\[
 R\int_{\R}|F''(\mu;v)|^2\dd v
 =R^2\int_{\R}|R\xi|^4|\widehat f(R\xi)|^2|M_\mu(\xi)|^2\frac{\dd\xi}{2\pi}.
\]
Restricting this nonnegative integral to $|\xi|\le\pi$ controls the intervening annulus.

For an increase by $H$ in log radius the convolution kernel is nonnegative with sum $A_1\le e^H$ by concavity of $1-e^{-s}$ in $s$. Thus $M_p(r+H)/M_p(r)\le e^{pH}$. Also
\begin{equation}\label{telescope}
 (1-z^p)\sum_iP_i^p=\sum_i[(zP_{i-1}+m_i)^p-(zP_{i-1})^p]
\end{equation}
is nondecreasing in $z$ by convexity, as is its right analogue. Since $1-z^p\asymp1/R$ this gives $M_p(r-H)/M_p(r)\le Ce^{-H}$. After squaring the multiplier bounds and dividing by $M_p(r)$, the low and high frequencies thus cost at most $Ce^{-(4-p)H}$ and $Ce^{-H}$ times their respective normalized bounds at $r+H$ and $r-H$. For these terms apply \eqref{prime} with $A_1^{-b'}\le2$, valid for sufficiently small $b'$ at fixed $H$. Using the bound on $F''(\mu;\cdot)$ on the annulus and $\sqrt Z\le\|D(\mu)\|+Cb'\sqrt Z$ gives
\[
 \Lambda(r)\le C_H\cH(r)+C_H(b')^2\Lambda(r)
       +Ce^{-H}(\Lambda(r-H)+\Lambda(r+H)).
\]
Here $p\le3$. A convolution shift by $H$ costs at most $e^{H/10}$. First choose $H$ large, then $b'$ small enough to absorb the translated and untranslated multiples of $\wt\Lambda$. The range $0\le r'<H$ contributes $O(e^{-cr})$ at center $r$ after convolution, since $\Lambda\le C$. Thus
\begin{equation}\label{freq}
 \wt\Lambda\le C\wt{\cH}+C e^{-cr}.
\end{equation}

\subsection{From curvature to a test at the cut}

Work at $R\ge7$ so that every $R/j$ used below is at least one. Use $Z_0=Z+M_p/R^2$. Let $B_i^-$ be the supremum of $|F'|+|F''|+|F'''|$ over $[y_i-1,y_i]$ and $B_i^+$ the right-hand counterpart for $G$ over $[y_i,y_i+1]$. These are readable, with $B_i^-\le CP_i$, $B_i^+\le CQ_i$. For a partition of $\Z$ into consecutive sections $I$ of $n_0\le R$ indices, let $S_I,B_I^\pm$ be the respective maxima. Then
\begin{align}
 \sum_{j=1}^7\big(\|S^{b'}(P_{\cdot,j}-P/j)\|^2+
 \|S^{b'}(Q_{\cdot,j}-Q/j)\|^2\big)&\le C Z_0,\label{square}\\
 \E\sum_I S_I^{2b'}((B_I^-)^2+(B_I^+)^2)&\le C Z_0/n_0 .\label{sup}
\end{align}
For \eqref{square} take $R'=R/j$ in \eqref{osc} and use $A_1=1/j+O(1/R)$. On the positive half-line $f=\sum a_j e^{-jv}$ with $\sum a_j/j=1/7$ and $\sum a_j(-j)^k/j=0$ for $1\le k\le4$. The cell expansions of $F$ and $G$ use $P_{i,j}$ on $[y_i,y_{i+1}]$ and $Q_{i,j}$ on $[y_{i-1},y_i]$, respectively. The exponential coefficients vary by $O(1/R)$ across each cell. Hence the expected integrals of the squares of the first four derivatives with weights $S^{2b'}$ are $O(Z_0/R)$ by \eqref{square} and the cancellations above. Enlarge each section by two units in the $v$ coordinate on both sides. The weights on it are comparable by \eqref{SD}, and the overlap is at most $CR/n_0$. The one-dimensional Sobolev inequality on these enlarged intervals gives \eqref{sup}.

At $y_i$ put
\[
 w_i^-=\frac{|FF''-(F')^2|}{P_i^2},\qquad
 w_i^+=\frac{|GG''-(G')^2|}{Q_i^2}.
\]
Fix $0<\alpha_0<1/100$ and call a cut regular if $F(y_i)\ge\alpha_0 P_i>0$. For $R$ sufficiently large,
\begin{equation}\label{regular}
 M_p\cH\le C M_p/R^2+C\alpha_0^{4/3} Z_0+
 C\alpha_0^{-2}\E\sum_{\rm regular}P_i^p(w_i^-)^2 .
\end{equation}
Indeed, writing $U=F''-(F')^2/F$ where $F>0$ and zero otherwise, integration of $(F^{2b'-1}(F')^3)'$ gives
\[
 \int F^{2b'} U^2=\int F^{2b'}(F'')^2+
 \frac{1+4b'}3\int_{\{F>0\}} F^{2b'-2}(F')^4 .
\]
The sixth-order onset and exponential decay remove the boundary terms. For $1\le k\le3$ the bound $|f^{(k)}(v)|\le C f(v)^{1-k/6}e^{-kv/6}$ on $v\ge0$ and H\"older give
\[
 |F^{(k)}(v)|\le C F(v)^{1-k/6} P_i^{k/6}
 \qquad (y_i\le v\le y_{i+1}).
\]
In particular $|F''|+|U|\le C F^{2/3}P_i^{1/3}$ there.

Where $F(y_i)<\alpha_0 S_i$ we have $S_i/14-F(y_i)>(1/14-\alpha_0)S_i$. By \eqref{square}, $\|S^{b'}(F(y_i)-P_i/7)\|^2\le C Z_0$. Since $2P=S+D$, the expected sum of $S_i^p$ over these indices is $O(Z_0)$. On their cells $F\le2\alpha_0 S_i$ for sufficiently large $R$, so their cost for both $|F''|^2$ and $|U|^2$ with weight $S_i^{2b'}$ is $O(\alpha_0^{4/3}Z_0)$ after multiplication by $R$ and averaging.

On the remaining cells $F\ge\alpha_0 S_i/2$ and the left endpoints are regular. Bound $S_i^{2b'}$ by $(2/\alpha_0)^{2b'}F^{2b'}\le2F^{2b'}$ for sufficiently small $b'$. Apply the integral identity on the full line, then use $F\le S_i$ to return to the cell weights on the $U^2$ side. Differentiating $U$ and using the bounds on $F^{(k)}$ gives $|U'|\le CP_i$. Consequently $|U(v)-U(y_i)|\le CP_i/R$ and $|U(y_i)|\le P_i w_i^-/\alpha_0$. At these left endpoints $P_i\ge F(y_i)\ge\alpha_0 S_i$, so $S_i^{2b'}P_i^2\le\alpha_0^{-2b'}P_i^p\le2P_i^p$. Summing proves \eqref{regular}.

Set $e_i=\max_{1\le j\le7}|P_{i,j}/P_i-Q_{i,j}/Q_i|$ and $\Delta_*=\sum_{j=1}^7\Delta(r-\log j)$. Let $E_p=0$ at $p=2$ and $L^{-40}$ otherwise. We have
\begin{align}
 \Gamma(e_i^2)&\le C(\Delta_*+E_p),\label{angle}\\
 \Gamma((B_i^-/P_i)^2+(B_i^+/Q_i)^2)&\le C(\Delta+Z_0/M_p).\label{readB}
\end{align}
For \eqref{angle} test the lengths of $(P_i^q,P_{i,j}^q)$ and $(Q_i^q,Q_{i,j}^q)$ in \eqref{testF} and subtract their dot product. The arithmetic mean bound on squared norms leaves at most $M_p(r)\Delta(r)+M_p(r-\log j)\Delta(r-\log j)$. Here the same $\gamma_i,k_i$ serve at both radii and $M_p(r-\log j)\le M_p(r)$. Use
\[
 \sqrt{(1+x^2)(1+y^2)}-1-xy\ge(x-y)^2/4
 \quad (0\le x,y\le1)
\]
on the ratios raised to the power $q$. For counts $|x-y|\le2|x^q-y^q|+L^{-20}$ by truncating both inputs from below at $L^{-20}$, since $qL^{-20(q-1)}\ge1/2$. Sum over $j$.

For \eqref{readB}, test $(1+U_i)P_i^q,Q_i^q$ with a left-readable $0\le U_i\le1$. This yields $\Gamma(U)\le\Delta+C M_p^{-1}\E\sum P_i^p U_i$. Take $U_i$ proportional to $(B_i^-/P_i)^2$, and use the reflected argument for $B_i^+$ and \eqref{sup} at $n_0=1$.

Conversely, for left-readable $0\le U_i(w)\le1$ nonincreasing in $w$, test $(1-U_i(w))P_i^q,Q_i^q$. Since $(1-U)^2\le1-U$ and $\cK_i(1)\le k_i$, the arithmetic mean of the squared norms divided by $M_p$ is at most
\[
 \Delta+\Gamma(1)-\frac{1}{2M_p}\E\sum_{\rm left}P_i^p\cK_i(U_i).
\]
The product side is $\Gamma(1)-\Gamma(U_i(v_i))$. Thus
\begin{equation}\label{transfer}
 M_p^{-1}\E\sum_{\rm left} P_i^p\cK_i(U_i)\le2\Delta+2\Gamma(U_i(v_i)).
\end{equation}
The unmodified test also bounds the expected sum of $P_i^p+Q_i^p$ beyond the two real ends by $2M_p\Delta$. These terms occur in the full norm over $\Z$ and are absent from the physical test.

\subsection{Two cuts and summation of rates}\label{charging}

At an internal regular cut $i$ and an earlier internal cut $k$ with $0<v=(i-k)/R\le a_0$, for sufficiently small fixed $a_0$,
\begin{equation}\label{twocut}
 w_i^-\le C_{\alpha_0}\left(\frac{e_i+e_k}{v}
               +v(B_i^-/P_i+B_k^+/Q_k)\right).
\end{equation}
The exponential expansions at an internal cut compare the vectors $(F,F',F'')/P$ with $(G,-G',G'')/Q$ to within $Ce_i$ componentwise. Thus $|w_i^--w_i^+|\le Ce_i$. Since $w_i^-$ is bounded and $v\le1$, we may assume $e_i,e_k$ are smaller than a fixed sufficiently small multiple of $\alpha_0$.

Take $a_0$ small in terms of $\alpha_0$. Regularity and $B_i^-\le CP_i$ give $F\ge\alpha_0 P_i/2$ throughout $[y_k,y_i]$. As $P_k\le e^v P_i$, this bounds $F(y_k)/P_k$ below. The comparison at $k$ now gives $G(y_k)\ge c_{\alpha_0}Q_k$. By $B_k^+\le CQ_k$ we have $G\ge c'_{\alpha_0}Q_k$ on the interval after decreasing $a_0$. Since $Q_i\le e^vQ_k$, both normalized observations are bounded below at both endpoints. For $A=F'/F$ and $D=-G'/G$ on this interval we therefore have at $j=i,k$
\[
 |A-D|(y_j)\le C_{\alpha_0}e_j,\qquad |A'+D'|(y_j)\le C_{\alpha_0}e_j.
\]
The second derivatives of $A,D$ are bounded by $C_{\alpha_0}B_i^-/P_i$ and $C_{\alpha_0}B_k^+/Q_k$, respectively. Compare $(A-D)'(y_i)$ with the difference quotient across the interval. Its modulus is at most $C_{\alpha_0}(e_i+e_k)/v$ plus $v$ times the sum of these bounds. Adding the estimate for $A'+D'$ controls $2A'(y_i)$. Since $w_i^-=(F(y_i)/P_i)^2|A'(y_i)|$, this proves \eqref{twocut}.

Write $l_r=\ell$ for counts and $l_r=\min(l,2+r)$ otherwise. Take small constants $\omega,\theta_1>0$ and
\[
 n_0=\lfloor a_0R\rfloor,\quad m=\lfloor\theta_1 n_0/l_r\rfloor,\quad A_0=\omega n_0,\quad
 V_i=\sum_{j=i-m+1}^{i-1} b_j,\quad W_i=\sum_{j=i-n_0}^{i-m}b_j.
\]
Here $b_j=0$ outside the internal cuts. For $R\ge C l_r$ with a sufficiently large constant, $m,A_0\ge1$, $m<n_0$ and $R/m\le C_{a_0,\theta_1}l_r$. For a fixed large $C_1$ the contribution to $\Gamma((w_i^-)^2)$ from regular internal cuts satisfying $V_i+b_i\le C_1(A_0+W_i)$ is at most
\begin{equation}\label{charge}
 C_{\alpha_0,C_1}\left[(R/m)^2(\Delta_*+E_p)
            +(a_0^2+\omega)(Z_0/M_p+\Delta)\right].
\end{equation}
To verify it, split $w_i^-$ into dyadic ranges $[\tau,2\tau)$. If
\[
 (R/m)e_i+a_0(B_i^-/P_i+B_i^+/Q_i)\ge c_{\alpha_0}\tau ,
\]
the contribution is controlled by \eqref{angle}--\eqref{readB}. Call the other positions good, taking $c_{\alpha_0}$ small. For each good $i$, every internal cut $k\in[i-n_0,i-m]$ satisfies
\[
 (R/m)e_k+a_0 B_k^+/Q_k\ge2c_{\alpha_0}\tau
\]
by \eqref{twocut}, since $m/R\le v\le a_0$ and we choose $3C_{\alpha_0}c_{\alpha_0}<1$. In a section of $n_0$ indices let $i_*$ be the last good cut in the current range among those under consideration. Every other such cut in the section lies fewer than $m$ indices before $i_*$, since an earlier one in $[i_*-n_0,i_*-m]$ would violate its own good-cut condition. Thus their total rate, including $i_*$, is at most $C_1(A_0+W_{i_*})$.

At every internal $k$ in this earlier window we have $P_k\ge F(y_k)\ge c_{\alpha_0}P_{i_*}$ and $Q_k\ge e^{-a_0}Q_{i_*}$. Moreover the good cuts within a section have comparable $P$ values and comparable $Q$ values, even across dyadic ranges. Indeed for two such cuts $j<i$, regularity and the derivative bound give $c_{\alpha_0}P_i\le F(y_j)\le P_j\le e^{a_0}P_i$. At $j$ the angle error is small since $w_j^-$ is bounded. Hence $G(y_j)\ge c_{\alpha_0}Q_j$ and $Q_i\ge G(y_i)\ge c'_{\alpha_0}Q_j$ after decreasing $a_0$. The reverse bound is $Q_j\ge e^{-a_0}Q_i$.

For the $W_{i_*}$ part use $b_k\le C\gamma_k$ and sum at the earlier cuts. Each $k$ occurs in the windows of at most two sections per range. The sum of $\tau^2$ over applicable dyadic ranges is at most $C_{\alpha_0}((R/m)^2 e_k^2+a_0^2(B_k^+/Q_k)^2)$ by the lower bound at $k$. Apply \eqref{angle} and \eqref{readB}.

For the $A_0$ part take a good cut in the largest occupied range of each section. There $\tau P_i\le CB_I^-$ and $\tau Q_i\le CB_I^+$, since $|w_i^--w_i^+|\le Ce_i$ and $c_{\alpha_0}$ is small. By comparability and geometric summation over ranges the unnormalized cost per section is at most $C_{\alpha_0,C_1}A_0 S_I^{2b'} B_I^-B_I^+$. Apply \eqref{sup} and $A_0/n_0=\omega$ to obtain \eqref{charge}.

\lead{Removing the weight of a cut}
In \eqref{transfer} use
\[
 U_i(w)=C^{-1}(w_i^-)^2\ind_{\{i\ {\rm regular}\}}
               \ind_{\{V_i+h(w)\le C_1(A_0+W_i)\}},
\]
with $C$ large enough that $U_i\le1$. The sums $V_i,W_i$ omit the crossing gap, use only earlier retained gaps and are padded with zeros at the left end. This factor is therefore left-readable and nonincreasing in $w$. At $v_i$ its support satisfies the condition in \eqref{charge}, since $b_i\le h(v_i)$.

Outside the tails and the excluded small physical gaps, the substitution $u=Y(w-\alpha)-Y((v_i-\alpha)_+)$ gives $\cK_i(\dd w)=k_i e^{-u}\dd u$ for $u\ge0$. On $0\le u\le1$,
\[
 Y(w)\le Y(v_i)+1+\alpha B,\qquad h(w)\le C(1+b_i).
\]
For the first bound use $Y(w)-Y(w-\alpha)\le\alpha B$. For the second use $h\asymp\min((1+Y)^2,B)$ above rate one, $Y=O(1)$ below rate one and $h(v_i)=O(\chi^4)$ for the omitted small positive ages of the shifted rule. At the right end use $u=Y(w-\alpha)$ and $b_i=0$. If $V_i+b_i\le A_0+W_i$, a fixed large $C_1$ makes the second indicator one throughout $0\le u\le1$, since $A_0\ge1$. This range has $\cK_i$-mass at least $1-e^{-1}$. By \eqref{transfer} the corresponding normalized regular sum in \eqref{regular} is thus bounded by a constant times \eqref{charge} plus $O(\Delta+E_{\rm cut})$. Here $E_{\rm cut}$ covers the excluded and tail gaps, while $\Delta$ covers the squares beyond the real ends.

\lead{Counting the exceptions}
Call a position exceptional if $V_i+b_i>A_0+W_i$. In a section $I=[s,s+n_0)\cap\Z$ put
\[
 F_s(j)=A_0+\sum_{s\le k<s+j}b_k\qquad (0\le j\le n_0).
\]
Count the first $m$ positions separately, as their recent window can meet the preceding section. For $m\le j<n_0$, $i=s+j$ exceptional implies
\[
 F_s(j+1)-F_s(j+1-m)=V_i+b_i>A_0+W_i\ge F_s(j+1-m).
\]
Indeed $i-n_0\le s$ and the older window contains every index from $s$ through $i-m$. Thus each such position contributes more than $\log 2$ to the nonnegative sum
\[
 \sum_{j=m}^{n_0-1}\log\frac{F_s(j+1)}{F_s(j+1-m)}
 =\sum_{h=1}^{m}\log\frac{F_s(n_0-m+h)}{F_s(h)}
 \le m\log(1+B/\omega).
\]
There are at most $m[1+\log_2(1+B/\omega)]$ exceptions in the section. More generally for integers $0\le u<n\le n_0$ their number on $u\le j<n$ is at most
\[
 m\left[1+\log_2\frac{F_s(n)}{F_s(u+1)}\right].
\]
Indeed if $n-u>m$ count the first $m$ positions separately, then sum from $j=u+m$ to $n-1$. Each one-step increment of $\log F_s$ between $u+1$ and $n$ occurs at most $m$ times. If $n-u\le m$ the claim is immediate.

For counts $\log(2+B)=O(\ell)$. Whenever $\log(2+B)\le C l_r$ the section bound gives $O_\omega(\theta_1 n_0)$ exceptions, with the fixed comparison constant understood. Since $P_i w_i^-\le C B_I^-$, the exceptional part of the unnormalized regular sum in \eqref{regular} is at most
\[
 C_\omega\theta_1 n_0\,\E\sum_I S_I^{2b'}(B_I^-)^2
 \le C'_\omega\theta_1 Z_0
\]

\subsection{Small radii and the shared perturbation}
We now give a fixed-time proof of the weighted exception estimate. It handles all three quadratic rules. Work with the original points in a band, before merging. Set
\[
 J_1=\lceil R^2\rceil,\qquad k_0=\lceil24\log_2(2+R)\rceil,\qquad
 k_*=\lfloor(\log_2 B)/2\rfloor-10 .
\]
For $k_*<k_0+2$ we have $\log(2+B)=O(2+r)$ and the previous count suffices. Otherwise assign each gap its $b_i$ if retained. For positive rates before tangency round $\log_2(1/(1-v))$ to the nearest integer with fixed tie convention. Pool levels above $k_*$ and all positive tangent rates into $k_*+1$. Through level $k_*$ the derivative is below the cap uniformly by \eqref{pert} and the fixed margin in $k_*$. For $k\ge k_0$ the assigned rate is comparable to $2^{2k}$, also for the pool.

From the gap just after an original point $b$, list the first $J_1$ retained gaps or all remaining ones if fewer. Zero-rate gaps count without a level. Let $\mathcal J_{b,k}$ denote the event that level $k\ge k_0$ is followed in this list by a level at least $k+3$, and put $\mathcal J_b=\bigcup_k\mathcal J_{b,k}$. Necessarily $k\le k_*-2$. Fix the original pattern, band shift and perturbations except $\xi_k$. Membership and retention probabilities at the higher candidate levels are independent of $\xi_k$. Its bump ends by log coordinate $k+1$, before all higher candidates and before tangency. On its support $Y=O(2^k)=O(\sqrt B)$ and the floor is inactive since $\sqrt B=o(H)$ in both rules with floors. In the constant rule the excluded gaps have age above $3/2$. Thus only pre-tangent gaps in the support of the bump can vary. For $u=\xi_k$, all probabilities $c_u(d)$ are nonincreasing and on their varying range
\[
 0\le\lambda_k(d)=-\partial_u\log c_u(d)\le C2^{-k} b(d),
\]
where $b(d)$ is the rate if retained. On level $k$ itself the derivative is at least $c2^k$. These assertions use the restriction on $k$, including for neighboring levels in the support.

Condition also on the higher candidate marks. The second member of a witnessing pair must be among the first $J_1$ retained higher gaps after $b$. For each such candidate count retained level-$k$ gaps preceding it and following $b$. Given $u$ this count is a sum of independent indicators with mean $\mu(u)$ and variance at most $\mu(u)$. If the eligible set is nonempty, $-(\log\mu)'\ge c2^k$. A witness requires the count to be between one and $J_1$. Bound this probability by $\mu$ below mean one, by one up to mean $2J_1$ and by $4/\mu$ above it, by Markov and Chebyshev. Integrating in $\log\mu$ and removing the conditioning on higher marks gives, for the remaining conditional probability $p_{b,k}(u)$,
\[
 \int_0^1 p_{b,k}(u)\,du\le A_k=C J_1(1+\log J_1)2^{-k}.
\]

\lead{Pair weights}
For original points $a\le b$ in the band let $Z_{ab}=z^{N_{ab}}$ for the number $N_{ab}$ of retained intervening gaps. Given all perturbations and the pattern, the labels determining this weight are disjoint from those in $\mathcal J_{b,k}$. Its conditional mean $W_{ab}(u)=\prod_{a\le j<b}(1-(1-z)c_u(d_j))$ is increasing. Thus the conditional integral of the product over $u$ and labels is at most $A_k W_{ab}(1)$. The common endpoint must now be controlled after summing pairs.

Let $\mathcal E_k(u)$ sum $W_{ab}(u)$ times the original masses $m_a^0m_b^0$, with multiplicity two off the diagonal, over bands and pairs, averaging the other variables. It is increasing, absolutely continuous and integrates to $\cD$. Differentiation of the products gives
\[
 \mathcal E_k'(u)=2(1-z)\E^{(u)}\sum_{\rm internal}\lambda_k(d_i) P_i Q_i .
\]
Indeed a differentiated factor supplies $(1-z)c_u(d_i)\lambda_k(d_i)$, where $c_u$ restores retention and the other factors give the two fields excluding this gap. Integrating first restores the full randomization. Now \eqref{testF} and $b_i\le C\gamma_i$ imply
\[
 \mathcal E_k(1)-\mathcal E_k(0)
 \le C2^{-k}(1-z)\E\sum b_iP_iQ_i
 \le C2^{-k}\cD .
\]
Thus $\mathcal E_k(1)\le(1+C2^{-k})\cD$ by monotonicity. Summing $A_k\mathcal E_k(1)$ bounds the weighted contribution of $\mathcal J_b$ including the diagonal by $C(2+R)^{-8}\cD$. We have used the cut inequality only after integrating the perturbation.

\lead{From source pairs to sections}
Let $u(b)$ denote the merged block of original point $b$. In $P_i^2$ a pair $a\le b$ contributes its mass product times $Z_{ab}z^{2j}$ at $j=i-u(b)\ge0$, with multiplicity two off the diagonal. By \eqref{geo} the normalized offset weights are $(1-z^2)z^{2j}$, with total mass $z^{2J_1}\le e^{-2R}$ at $j\ge J_1$.

At a regular cut the terms at offsets below $n_0$ contribute at most $a_0^6 P_i$ to $F(y_i)$. Choose $a_0^6\le\alpha_0/2$. As $f(v)\le e^{-v}$ for $v\ge0$, the sources at offsets at least $n_0$ supply at least $\alpha_0P_i/2$ of $P_i$. Squaring this partial sum gives at least $\alpha_0^2 P_i^2/4$ from pairs with $i-u(b)\ge n_0$.

Discard regular positions with no pair satisfying $n_0\le i-u(b)<J_1$ and $\mathcal J_b^c$. Their total expected $P_i^2$ is at most $C_{\alpha_0}((2+R)^{-8}+e^{-2R})M_2$ by the pair estimate and the offset tail. The same bound up to a constant applies to their contribution in \eqref{regular} since $w_i^-$ is bounded. In each section starting at $s$ take the last remaining regular position $i$, if any, and a witnessing pair. All internal cuts of the section through $i$ belong to the first $J_1$ retained gaps after $b$, because $u(b)\le i-n_0<s$ and the gap at $i$, if internal, is number $i-u(b)+1\le J_1$.

Before the first level $\ge k_0$ in this portion, rates are at most $C2^{2k_0}$. On this initial segment $F_s(j)/A_0\le1+C2^{2k_0}/\omega$, so the localized count costs $O_\omega(m(2+r))$ positions. If a first high level occurs at $s+u$, every later rate through $i$ is at most $C b_{s+u}$ by $\mathcal J_b^c$. Taking $n=i-s+1$ gives
\[
 F_s(n)/F_s(u+1)\le 1+Cn_0
\]
since $F_s(u+1)\ge b_{s+u}$. The second part costs another $O(m(2+r))$ positions. Combining this bound with the full-section bound involving $\log(2+B)\le C l$ gives $O_\omega(m l_r)$ exceptions among the remaining regular positions. As $m l_r\le\theta_1 n_0$, \eqref{sup} again gives an error $O_\omega(\theta_1 Z_0)$.

\begin{proof}[Conclusion of Lemma~\ref{radlem}]
Fix the frequency parameter in \eqref{freq}. Given $\zeta>0$ choose $\alpha_0$ small in \eqref{regular}, then $a_0,\omega$ small in \eqref{charge} and finally the local $\theta_1$ small in the exceptional count. For counts take $N$ large enough for all restrictions on $b'$. We have shown
\[
 \cH\le\zeta\Lambda+C_\zeta\{l_r^2(\Delta_*+E_p)+R^{-2}+E_{\rm cut}\}
 \quad(R\ge C_\zeta l_r)
\]
on the pointwise range. Elsewhere $\cH\le C$ by the cell estimate. In the quadratic cases $R<C_\zeta l_r$ forces bounded $r$. Convolve and apply \eqref{freq}. At $0\le r'\le2r+2$ we have $l_{r'}\le2l_r$, and farther away $l_{r'}\le2+r'$ costs only an exponential tail since $\Delta\le C$. Fixed translations in $\Delta_*$ cost constants. With a floor, the convolution mass above $H/16$ is $O(e^{-cH})$ at centers $r\le2t$ since $t=o(H)$. For counts at $A\ell$ the mass below $\log(C_\zeta\ell)$ is $O(L^{-12})$ for large $A$, as are the convolved $R^{-2}$ and $\ell^2E_p$ errors. Absorb the multiple of $\wt\Lambda$ by choosing $\zeta$ small, and use $2\eta\le\Lambda+C/R^2$ in \eqref{geo} for $p=2$.
\end{proof}

\section{The count estimate}\label{momproof}

\begin{proof}[Proof of Lemma~\ref{counts}]
It suffices to prove the estimate at $\epsilon_0=\ell^{-30}$. For $0<\epsilon<\epsilon_0$ set $\lambda=(1+\epsilon)/(1+\epsilon_0)$. Since $2+\epsilon=(1-\lambda)+\lambda(2+\epsilon_0)$, H\"older's inequality gives
\begin{align*}
 \E K^{2+\epsilon}
 &\le (\E K)^{1-\lambda}(\E K^{2+\epsilon_0})^\lambda\\
 &\le \exp\{(1+\epsilon)T+\lambda C\ell^6 J\}\E K .
\end{align*}
The same $C$ therefore works throughout. We use this interpolation only at the original length. In the recursion we keep $p=2+\epsilon$ fixed while recomputing the scales at each shorter length. The local upper bound $(\log\log N)^{-30}$ then increases, so even the original endpoint becomes an interior exponent. We therefore prove the one-step estimate uniformly for $0<\epsilon\le\ell^{-30}$. The exponent $\theta$ in $x_0=L^\theta$ is fixed in $(1-\beta,1)$ independently of $N$ and $p$.

Use the count rule of Section~\ref{distance} and assume $\E K>0$, since otherwise the result is immediate. We have $k_i=1$ and $\Delta=1-\Gamma(1)$. Put $H_1=\ell^6$. We first prove
\begin{equation}\label{high}
 \Gamma(\ind_{\{b_i\ge H_1\}})\le C\Lambda+C L^{-20}.
\end{equation}
The cap throughout the time interval exceeds $H_1$ since $H_1=o(B(\tau(x_0)))$. Between rates $H_1/2$ and $H_1$ the increase in $Y$ is at least $c\sqrt{H_1}$ by $dY=h\dd v$ and $h'\le C h^{3/2}$. Divide the increase into $\lceil\ell\rceil$ equal parts. Write $h_j$ for the successive rates, starting at $h_0=H_1/2$, and $G_j=\Gamma(\ind_{\{b_i\ge h_j\}})$. In \eqref{testF} multiply both readings $P_i^q,Q_i^q$ by $\ind_{\{h(w)\ge h_j\}}$. Outside the tail the change of variable $Y(w)-Y(v_i)$ gives the unit exponential law under $\cK_i$, starting from zero height at an exterior end. Thus from a rate below $h_{j-1}$ the kernel probability of this event is at most $e^{-c\ell^2}$. On the remaining internal cuts outside the tail we have $\gamma_i\ge cH_1$. Use
\[
 P_i^p+Q_i^p=2(P_iQ_i)^q+(P_i^q-Q_i^q)^2,\qquad
 |P_i^q-Q_i^q|\le C S_i^{q-1}|D_i|.
\]
The product term in the norms costs at most $(C/H_1)G_{j-1}$ and the difference term costs $C\Lambda$. Including the low starting rates and the tail bound gives $G_j\le(C/H_1)G_{j-1}+C\Lambda+C L^{-30}$. Since $(C/H_1)^{\lceil\ell\rceil}=o(L^{-20})$, iteration from $G_0\le1$ and summation of the geometric errors give \eqref{high}.

\lead{A tangent bound for deleting a boundary}
At a retained internal boundary $i$ put $P=P_i$, $Q=Q_i$, $\delta_z=1-z$ and $U_k=\sum_{l=0}^k z^{k-l}m_{i+1+l}$. Deletion removes the cut at $i$ and changes the rightward left sums from $z^{k+1}P+U_k$ to $z^kP+U_k$ for $k\ge0$. The increment in $\sum_j P_j^p$ is therefore
\[
 \Delta_i^-=-P^p+p\delta_z P\sum_{k\ge0}z^k\int_0^1 X_{k,y}^{p-1}\dd y,\qquad
 X_{k,y}=(z+y\delta_z)z^kP+U_k .
\]
For $x\ge0$,
\[
 0\le x^{1+\epsilon}-1-(1+\epsilon)(x-1)\le C\epsilon(x-1)^2
\]
by the integral remainder, since $(1-t)(1+t(x-1))^{\epsilon-1}\le1$ for $0\le t<1$. Take $x=X_{k,y}/P$ with $P>0$ at an internal cut. Summing in $k$ first gives $\sum_k z^k U_k=Q/(1-z^2)$, whence
\[
 \delta_z\sum_{k\ge0}z^k\int_0^1(X_{k,y}-P)\dd y=Q/(1+z)-P/2.
\]
The constant and linear terms together are
\begin{align*}
 &(p-1)[(1-p/2)P^p+(p/2)P^{p-1}Q]+O(S_i^p/R)\\
 &\hspace{15mm}\le(p-1)(PQ)^q+O(S_i^p/R),
\end{align*}
using $x^q\ge1+q(x-1)$ at $x=Q/P$ and $(1+z)^{-1}=1/2+O(1/R)$. Since $X_{k,y}-P_{i+1+k}=y\delta_z z^k P$, the remaining error is bounded by
\[
 C\epsilon\delta_z\sum_{k\ge0}z^k P_i^{p-2}|P_{i+1+k}-P_i|^2+C\epsilon\delta_z^2 P_i^p .
\]
Sum the first term over $i$, use $P_i^{p-2}\le S_i^{2b'}$ and the translation bounds after \eqref{osc} with $2P=S+D$. Its expectation is at most
\[
 C\epsilon Z\delta_z\sum_{k\ge0} z^k(1+k/R)^2 e^{\epsilon(k+1)/R}\le C\epsilon Z.
\]
Thus on $b_i\le H_1$ the total error weighted by $\gamma_i$ is at most $CH_1(\epsilon Z+M_p/R)$ in expectation, using $\E\sum S_i^p\le C M_p$. The right sums obey the reflected calculation.

\lead{Large rates}
The part with $U_k=0$ cancels the lost term $-P^p$ exactly, since
\[
 p\delta_z\sum_{k\ge0} z^{kp}\int_0^1(z+y\delta_z)^{p-1}\dd y
 =(1-z^p)\sum_{k\ge0}z^{kp}=1.
\]
Integrate the remaining difference in $U_k$ to obtain the nonnegative formula
\[
 \Delta_i^-=\frac{p(p-1)}{1+z}(PQ)^q\,\E_i A_i^\epsilon,\qquad
 A_i=\frac{(z+y\delta_z)z^k P+s U_k}{\sqrt{PQ}}.
\]
Under $\E_i$, $y,s$ are independent uniforms on $[0,1]$ and $k$ independently has probabilities $(1-z^2)z^k U_k/Q$. These sum to one by the earlier identity. Since $U_k\le z^{-k}Q$ and the numerator defining $A_i$ is at least $z^{k+1}P$,
\[
 |\log A_i|\le C+(k+1)/R+\tfrac12|\log(P/Q)|.
\]
On $|\log(P/Q)|>h$ we have $(PQ)^q\le e^{-qh}(P^p+Q^p)$. Hence the $\Gamma$-mass of this event is at most $2B e^{-qh}$. Also $\Gamma(\E_i e^{k/(2R)})\le C$. To see this interchange the sums over $k$ and $0\le l\le k$. As $e^{k/(2R)}=z^{-k/2}$, summing first over $k\ge l$ gives
\[
 \E_i e^{k/(2R)}
 =\frac{1-z^2}{1-z^{3/2}}\frac{Q_i(2R)}{Q_i(R)}
 \le C Q_i(2R)/Q_i(R).
\]
Use $P_i^q$ and $Q_i^{q-1}Q_i(2R)$ in \eqref{testF}. By H\"older's inequality the squared norm of the second test is bounded by
\[
 (2M_p(r))^{1-2/p}(2M_p(r+\log2))^{2/p}\le 8 M_p(r),
\]
where we used $M_p(r+\log2)\le 2^p M_p(r)$. Consequently
\[
 \Gamma(\PP_i(|\log A_i|>h))\le C(1+B)e^{-ch},\qquad h\ge0,
\]
where $\PP_i$ denotes the law used in $\E_i$. As $B\le L^C$ and $\epsilon<c/2$, integration shows that $|\log A_i|>C_2\ell$ contributes at most $L^{-20}$ even with the factor $A_i^\epsilon$ for sufficiently large fixed $C_2$. Elsewhere $A_i^\epsilon\le1+C\epsilon\ell$. Since $p/(1+z)=1+O(\epsilon+R^{-1})$, the excess over coefficient $p-1$ on $b_i>H_1$ with rates $\gamma_i$ is at most
\[
 C(\epsilon\ell+R^{-1})\Gamma(\ind_{\{b_i>H_1\}})+CL^{-20}
\]
after normalization.

Differentiate the conditional multilinear polynomial in the retention probabilities. For each gap its contribution equals the expectation of its deletion increment on retention, multiplied by the actual deletion rate. Outside the tail, \eqref{actual} and \eqref{unshift} bound the relative error in using $\gamma_i$ by $O(\chi\ell^6)$ for $0<b_i\le H_1$ and $O(\ell^{-6})$ above $H_1$. Indeed $x^{-2/3}\log^2 x=o(\chi)$ and $\chi B=O(\ell^{-6})$. Inactive gaps have both rates zero. The increments are nonnegative, so we may apply these relative errors separately to the preceding bounds. For a tail gap the original increment formula gives a bound $C K^p$ since $X_{k,y}\le K$ and $\delta_z\sum z^k=1$. Thus the tail cost after normalization is $O(e^{-T})$ as in Section~\ref{radius}. Combining both directions, applying \eqref{high} to the high rates and using $\Gamma(1)=1-\Delta$ yields
\[
 \partial_t\log M_p\le(p-1)(1-\Delta)+C(\epsilon H_1+\ell^{-6})\Lambda
       +C(\chi\ell^6+H_1/R+L^{-20}).
\]
The double integral formula also gives a uniform bound on the normalized derivative down to $R=1$, by $\Gamma(1)\le1$ and $\Gamma(\E_i A_i^\epsilon)\le C$. Extend $\log M_p$ constantly in $r$ below zero. Convolve at $r_*=A\ell$ with $A$ sufficiently large. By Lemma~\ref{radlem} the negative term $-(p-1)\wt\Delta$ absorbs the positive multiple of $\wt\Lambda$ up to $O(L^{-10})$, since $\ell^2(\epsilon H_1+\ell^{-6})=o(1)$. The convolution of $H_1e^{-r}$ for $r\ge0$ and the contribution from $r<0$ are $O((1+H_1)e^{-A\ell/10})$. Hence
\begin{equation}\label{mgrowth}
 \partial_t\wt{\log M_p}(r_*)\le p-1+C(\chi\ell^6+L^{-9}).
\end{equation}
Monotonicity in $r$ and the radius comparison preceding \eqref{telescope} make $\log M_p$ $p$-Lipschitz in $r$. The convolution kernel has finite first absolute moment, so removing the convolution at both time endpoints costs a bounded additive error.

\lead{Recursion at the initial scale}
For each integer $n\ge1$ let $A_p(n)$ be the supremum of $\E K^p/\E K$ over binary laws of length $n$ satisfying \eqref{cut} with $\E K>0$. Thus $1\le A_p(n)\le n^{p-1}$. At $t_0=\tau(x_0)$ use deterministic intervals of length $m=\lceil e^{x_0}\rceil$. We have $c_{t_0}(d)\ge\min(1,d/e^{x_0})$. For $\log d\ge x_0/2$ this follows from the logarithmic slope bound $B(t_0)\tau'(x_0/2)=o(1)$. Otherwise use $Y(v)\le B(t_0)t_0=o(x_0)$.

Number the nonempty intervals and denote their counts by $K_j$. For an original point in interval $j$ let $i$ be its merged block. The conditional $L^{p-1}$ norm of $P_i$ is at most $S_j'=C\sum_h e^{-c|j-h|/R}K_h$. Indeed bound $P_i$ by the sum over all sources with damping $z$ to the number of intervening retained gaps, and average each term as in Section~\ref{radius}, with $z^{p-1}$ in place of $z^2$. From \eqref{telescope},
$(1-z^p)\sum P_i^p\le p\sum_i m_i P_i^{p-1}$.
Distribute each mass over its original points and use the reflected argument for $Q$. H\"older and Young then give
\[
 M_p(t_0,r_*)\le CR\E\sum_j K_j(S_j')^{p-1}
 \le C R^p A_p(m)\E K,\qquad R=e^{r_*}.
\]
In the last step use $\sum_j K_j(S_j')^{p-1}\le C R^{p-1}\sum_j K_j^p$ and restore empty intervals before applying the bound at deterministic length $m$.

At $t_f=T+2+C_0T/B(T)$ all gaps have age at least $2+C_0T/B(T)$. Since $v_B<1$ and $B(t_f)\ge B(T)$ each retention probability is at most $e^{-C_0T}$. By a conditional union bound the contribution of incomplete merging to $\E K^p$ is at most $e^{-C_0T}\E K^{p+1}\le e^{-C_0T}\E K^4\le\E K/2$ for sufficiently large $C_0$ by \eqref{four}. On full merging each directional sum of powers is at least $K^p$. Hence $\E K^p\le2M_p(t_f,r_*)$.

We have $T/B(T)=O(\ell^6 J)$ and $\int_{t_0}^{t_f}\chi\dd t\le C J$, since $t_f/T\to1$ gives $x(t_f)\sim L$ and $\chi\dd t=u^2 x^{-2\beta}\dd x$. Integrate \eqref{mgrowth} and use the two endpoint bounds to get
\[
 \log A_p(N)-(p-1)T\le\log A_p(m)-(p-1)\tau(\log m)+C\ell^6 J.
\]
The error includes $p\log R=pA\ell$ and the $o(1)$ change from rounding $e^{x_0}$. Since $\log m\sim L^\theta$,
\[
 \frac{(\log\log m)^6 I_{2\beta}(\log m)}{\ell^6 I_{2\beta}(L)}
 \longrightarrow
 \begin{cases}0,&\beta<1/2,\\ \theta^7,&\beta=1/2.\end{cases}
\]
This limit is strictly below one in both cases. Choose a fixed contraction factor between the limit and one. The permitted upper bound on $\epsilon$ increases at shorter lengths, so we keep $p$ fixed during the recursion. Sum the resulting geometric series and use $A_p(m)\le m^{p-1}$ at the final bounded length. This proves the lemma.
\end{proof}

\section{The quadratic bounds with a decreasing radius}\label{quad}

\subsection{Large rates and growth}
For the three quadratic rules put $A_b=M_2^{-1}\E\sum b_iP_iQ_i$ and $G(u)=\Gamma(\1_{\{b_i\ge u\}})$. In \eqref{testF} multiply both readings $P_i,Q_i$ by $\1_{\{h(w)\ge u\}}$. For a sufficiently large fixed $C_3$ and large $u\le B$, the increase of $Y$ from rate $u/C_3$ to rate $u$ is at least $c\sqrt u$, since $h'\le Ch^{3/2}$ above one. The shift costs at most $\alpha B=o(1)$. Thus from lower rates the restricted kernel mass is at most $Ce^{-c\sqrt u}$ apart from the excluded cuts estimated by $E_{\rm cut}$. This includes real ends and the omitted small ages where $h=O(\chi^4)$. At other cuts use $\cK_i(1)\le k_i\le C$, $\gamma_i\ge c u/C_3$ and $P_i^2+Q_i^2=2P_iQ_i+D_i^2$ to obtain
\[
 G(u)\le Ce^{-c\sqrt u}+(C/u)G(u/C_3)+C(\eta+E_{\rm cut}).
\]
Since $\Gamma(1)\le C$, iteration a fixed $j$ times gives $G(u)\le C_j((1+u)^{-j}+\eta+E_{\rm cut})$. Integrating with $j=3$ yields
\begin{equation}\label{allb}
 M_2^{-1}\E\sum_i\{b_i^2P_iQ_i+b_i(P_i^2+Q_i^2)\}
        \le C(1+B\eta+B E_{\rm cut}).
\end{equation}
Indeed $b_i^2\le C b_i\gamma_i$ and $\E\sum b_iD_i^2\le B Z$. For the shifted rule we need a sharper bound on $b_i>H_*=l^6$. Divide the increase of $Y$ between rates $H_*/2$ and $H_*$ into $\lceil l\rceil$ equal parts. The preceding proof at successive thresholds $u_j$ gives
\[
 G(u_j)\le C e^{-c l^2}+(C/H_*)G(u_{j-1})+C(\eta+E_{\rm cut}),
\]
since even one height step exceeds $cl^2$. Thus $G(H_*)\le C(\eta+E_{\rm cut}+x^{-30})$. The left side of \eqref{allb} restricted to $b_i>H_*$ is at most $CB(\eta+E_{\rm cut}+x^{-30})$ by the same square identity.

For the shifted rule, at low rates
$k_i\le1+c_*\chi b_i+C(\chi^2 H_*^2+\chi^5)$
outside the tail, and $k_i-1\le C\chi b_i$ above $H_*$. In $\Delta$ replace the linear norm correction by $c_*\chi A_b$, at cost $C\chi B\eta$ from the squares of differences. The high-rate part in the norm and in \eqref{shiftbound} costs $C\chi$ times the restricted bound. Since $\Gamma(1)\ge A_b$ minus the error in \eqref{shiftbound}, this gives
\[
 (1-c_*\chi)A_b\le 1-\Delta+C(l^{-6}\eta+E_0+E_{\rm cut}).
\]
Here $\chi B=u l^{-6}$ and all smaller low-rate errors fit $E_0$. The correction in \eqref{actual} is supported at the cap and costs the same high-rate error. A deleted cut increases $\cD$ by $2(1-z)P_iQ_i$. Differentiation in the retention probabilities therefore multiplies the conditional increment on retention by the actual deletion rate and sums. As $2(1-z)M_2/\cD=2/(1+z)=1+O(e^{-r})$, dividing through by $1-c_*\chi$ gives
\begin{equation}\label{prepath}
 \partial_t\log\cD\le g(t)-\Delta+C\{\varepsilon(t)\eta+E_1(t)+e^{-r}\}.
\end{equation}
Here $g=1+c_*\chi$, $\varepsilon=l^{-6}$ and $E_1=E_0+e^{-ct}$.

For the unshifted quadratic rules $k_i=1$. Apply \eqref{unshift} and \eqref{allb}. In the fast rule the additional rate in \eqref{actual} is bounded by $C b_i^2/(t B)$, since it occurs only at $b_i=B$. Thus \eqref{prepath} holds with $g=1$ and
\[
\begin{array}{c|c|l}
 &\varepsilon(t)&E_1(t)\\ \hline
 \text{fast}&\chi B+1/t&\chi+x^{-2/3}\log^2x+1/(tB)+e^{-ct}\\
 \text{constant}&\chi B&\chi+(1+T_0)^{-3}+e^{-cB}.
\end{array}
\]
For the fast case $dt=ux^{-\beta}dx$, so $E_1$ is integrable, and for constant cuts $\chi T_0=o(1)$ gives a bounded integral. In all cases $\varepsilon l^2=o(1)$. In the shifted rule the integral of $E_0$ up to $x\asymp L$ is bounded by
\[
 C\left[1+\int_2^{CL}(\log x)^{45}
     (x^{-\beta-2/3}+x^{-3\beta}+x^{-1-\beta})\,dx\right]=O(E).
\]
For $\beta>1/3$ it is uniformly bounded. At equality the growing part is $O(\ell^{46})$. Below equality the first power is bounded by the second. These are the only larger errors needed in the long propagation.

\subsection{Integration along the path}
Extend $\log(\cD/R)$ constantly to $r<0$ and let $F_0$ be its convolution. Then $\partial_r F_0=-\wt\eta$. The part below zero in the time estimate costs $O(e^{-cr})$ by \eqref{prepath} at zero. For the rules with floors use centers $0\le r\le2t$. Beyond $H/16$ the rates are polynomially bounded in $x$ for the shifted rule and in $t$ for the fast rule. The convolution tail costs $O(e^{-cH})$ since $t=o(H)$. Apply \eqref{radq} to absorb the positive multiple of $\wt\eta$ by half the deficit. With $l_r\le2+r$, the other half gives
\begin{equation}\label{path}
 \partial_t F_0\le g(t)-\frac{c_0}{(2+r)^2}\wt\eta+C(e^{-cr}+E_1(t)).
\end{equation}
The convolution changes $\log(\cD/R)$ by at most ten by \eqref{geo}. We remove it only at the initial and terminal times.

\lead{Differentiation along the radius path}
Hold the band width and shift fixed. For each pattern the conditional energy is a finite sum over retention
decisions, and only finitely many physical gap lengths are possible at fixed vector length. Their
probabilities are locally Lipschitz in time, uniformly in the perturbation on compact time intervals. For each
perturbation all the probabilities are differentiable outside one null set of times. By Fubini, for almost
every time this holds for almost every perturbation, simultaneously at all radii. At such times both the
derivatives and the local difference quotients of the energy are bounded by a constant times the squared total
mass, uniformly in the radius. This follows by differentiating the products of probabilities, since the
damping factors are at most one. Only finitely many bands are occupied in each realization and their squared
masses sum to at most the squared total mass. The lower bound $\cD\ge D_2>0$ permits differentiation of the
logarithm under the convolution as well.

Thus $F_0$ is locally Lipschitz in time and has continuous radius derivative. Splitting each path increment
into a time increment at fixed radius and a radius increment at the new time gives the chain rule along the
paths below. We account for changes of width separately.

\subsection{Terminal radius one}

For either rule with a floor start at a fixed large $t_0$ with $r(t)=A_0\log t$, where $cA_0>1$ for the constant $c$
in \eqref{path}. To reach $r=0$ at a prescribed large $t_f$, switch to $r'=-c_0/[2(2+r)^2]$ at the time $t_b$
determined by
\[
 t_b+\frac2{c_0}\int_0^{A_0\log t_b}(2+v)^2\dd v=t_f .
\]
The left side is strictly increasing and unbounded, so $t_b\ge t_0$ for large $t_f$. Choose $t_0$ so that
$A_0\log t\le2t$ thereafter. The entire path is then admissible. During the increase the radius term is
nonpositive. During the descent the chain rule gives
\[
 \frac{d}{dt}F_0(t,r(t))\le g(t)-\frac{c_0\wt\eta}{2(2+r)^2}
                         +C(e^{-cr}+E_1(t)).
\]
The descent from $r$ takes $2((2+r)^3-8)/(3c_0)$ units of time. The integral of $e^{-cr}$ is bounded on the
increasing part by the choice of $A_0$ and on the descent by $(2/c_0)\int_0^\infty(2+v)^2e^{-cv}\dd v$. At the
start the expected pair weights for nonempty physical intervals $h,h'$ of Section~\ref{radius} are bounded by
$Ce^{-c|h-h'|/R}$ conditional on the pattern. The row sums are $O(R)$ and \eqref{far} bounds the sum of the
expected squared interval masses by $CD_2$ at fixed $x(t_0)$. Hence $\cD(t_0,r(t_0))\le CRD_2$.

\lead{Changes in band width}
At a doubling let $U=x^{\nu_1}$ in the shifted rule and $U=t^{\theta_1}$ in the fast rule. Then $t=o(U)$ and $U=o(w)$ for the old width $w$. Couple uniform shifts by reduction modulo $w$. Previously covered pairs cannot gain conditional weight by the insertion inequality. For two levels $i\ge k$ at difference $j=i-k\le U$, exactly $j$ of the $2w$ new shifts straddle the middle of a single new band. For any such shift, each of the $w-j$ old bands covering both levels is contained in that new band. Indeed if $k<m\le i$ is the middle boundary, an old initial level $a$ satisfies $i-w+1\le a\le k$, so $[a,a+w-1]\subset[m-w,m+w-1]$. By insertion the extra contribution is at most $j/(2(w-j))$ times the old shift average. Thus all near pairs cost at most $C(U/w)\cD$.
For $j>U$ use the nonempty physical intervals of the new band and denote by $K_{i,h}$ the count at
level $i$ in interval $h$. The contribution of levels $i,k$ in intervals $h,h'$ is bounded, conditionally on
the pattern, by
\[
 C e^{-c|h-h'|/R}2^{-j/2}
 (2^{2i} K_{i,h}^{4/3}+2^{2k}K_{k,h'}^4)
\]
by Young's inequality with powers $4/3,4$ applied to $2^{3i/2}K_{i,h}$ and $2^{k/2}K_{k,h'}$. For each term
sum the exponential over the other interval, then restore the empty intervals. Apply \eqref{four}, using
$K_{i,h}^{4/3}\le K_{i,h}^4$. At each fixed difference a level occurs at most twice, and $\sum_{i,h}2^{2i}\E
K_{i,h}\le D_2$ after summation over bands. The total contribution is at most $CR e^{Ct-c U}D_2$.

Consequently the increase in $F_0$ at $r\le2t$ is at most $C(U/w+e^{-c'U})$. Indeed $\cD\ge D_2$ and the far-pair contribution to the change of logarithm is bounded at $r'$ by $\log(1+C\exp((r')_++Ct-cU))$. Up to $r'=cU/2$ this is exponentially small, and beyond that the convolution absorbs the linear bound. Both costs sum over the doubling times since $x$ or $t$ there increases geometrically. At a terminal doubling include the final change once.

\lead{Consequences for the shifted rule}
At $x(t_f)\sim L$ integrate \eqref{path} and use $\int g(t)dt=P_a(x(t))+\mathrm{constant}$. This gives
\begin{equation}\label{single}
 \cD(t_f,0)\le e^{P_a(x(t_f))+CE}D_2.
\end{equation}
If the entire level span is at most half the terminal width then at least half the shifts put all points in one band. Thus the single-band energy satisfies the same estimate after adjusting the constant, using this comparison only at the endpoint.

If a fixed band is admissible throughout $s,t=T+o(T)$ with $t-s\ge\ell^4$, start at $r_*=A\ell$ with $cA>1$, hold this radius and descend as above. This takes only $O(\ell^3)$ time for the descent. The plateau costs $O(Te^{-cr_*})=O(1)$ and there are no band changes. Thus
\begin{equation}\label{relative}
 \cD(t,0)\le e^{P_a(x(t))-P_a(x(s))+CE} e^{-r_*}\cD(s,r_*).
\end{equation}
Independent Bernoulli sampling is allowed by fixing the labels, applying this linear comparison and averaging. One may multiply both sides by the inverse probability squared.

\lead{Fast rule}
End at $t_f=T+2$. The preceding long path gives $\cD(t_f,0)\le Ce^TD_2$ since $g=1$ and the error is integrable. Bounded $T$ follows from \eqref{far}. At the terminal time all gaps have age at least two and $Y\ge B>H$, so retention has probability $e^{-H}$. A union bound costs at most $e^{-H}\E K W_0^2$ in each band. Sum and average by \eqref{bandrough}, for a total $O(e^{-H+C(w+t_f)})D_2=O(D_2)$. Every pair within half the terminal width is covered for at least half the shifts. The rest cost $Ce^{CT-cw}D_2$ by \eqref{far} since $w/t_f\to\infty$. This proves the faster part of Lemma~\ref{growth}.

\begin{proof}[Proof of Lemma~\ref{macro}]
Use one band of width $\lceil C_1(1+T_0)\rceil$ as in Section~\ref{distance}, with $D_2$ denoting its diagonal
energy. By \eqref{far} we can suppose $T_0$ is large. Start at $t=2$ with $r=A_0\log(2+T_0)$, hold this
radius, then descend to zero at $T_0+2$. The descent takes $O(\log^3(2+T_0))<T_0$ units of time.

Initially all gaps of length at least $e^{2/\chi}$ are retained. On $\{K\le e^{1/\chi}\}$ each merged block
spans at most $e^{3/\chi}$ physical sites in distance, so meets at most two deterministic intervals of length
$\lceil e^{3/\chi}\rceil$. Split each block at the interval boundary if needed and use $(a+b)^2\le2(a^2+b^2)$.
By nonnegativity the sum of squared block masses is at most twice the sum of squared interval masses. The
latter has expectation $O(D_2)$ by \eqref{far}, since the clock at that length is bounded. On the complement
use \eqref{bandrough} to bound the expected squared total mass there by $Ce^{-1/\chi+C(1+T_0)}D_2=O(D_2)$,
since $\chi T_0=o(1)$. Geometric row sums give the starting bound $CRD_2$.

At $T_0+2$ all ages are at least two. Thus each retention probability is at most $e^{-B}$, and the expected
loss from incomplete merging is at most $e^{-B}\E K W_0^2=O(D_2)$ by \eqref{bandrough}, taking $C_0$
sufficiently large after $C_1$. Integration of \eqref{path} now yields $\E W_0^2\le C e^{T_0}D_2$ in each
band. Sum over the bands and average over integer shifts. Pairs with level difference at most half the width
are covered with probability at least $1/2$. Larger differences cost $O(D_2)$ for the full vector by summing
\eqref{far} with $C_1$ sufficiently large. This proves the lemma.
\end{proof}

\section{The two distances on the sampled line}\label{continuous}

We finish Lemma~\ref{growth} for $0<\beta\le1/2$. For $D=L^\beta$, $R_*=L^A$, $A\ge300$ sufficiently large, the required bound is
\[
 \E W_0^2\le \exp\{P_a(L)+C E\}D_2 .
 \tag{T1}\label{eq:T1}
\]

Assume first all positive masses belong to $[e^{-H_0},1]$ and $D_2>0$. Use the parameters
\[
 \begin{aligned}
 \epsilon&=\ell^{-30},\quad B=D/\ell^{10},\quad H_0=\ell^{40}J,\quad W=\ell^{80}J,\\
 s_0&=T-W,\quad s_1=T-\ell^5,\quad p_0=e^{-T+2W},\\
 \Lambda_0&=\ell^5+3+10T/B,\qquad \lambda=\Lambda_0/(s_1-s_0),\\
 t_1&=s,\quad t_2=s+\lambda(s-s_0),\quad
 a_1=1,\quad a_2=\exp(-2\Lambda_0+\lambda(s-s_0)).
 \end{aligned}\tag{T2}\label{eq:T2}
\]

Here $W$ denotes a time interval length. We have $T/D=O(J)$, $W=o(T)$, $\Lambda_0=O(\ell^{10}J)$, $\lambda=O(\ell^{-70})$ and $a_2\le1$ for $s_0\le s\le s_1$. Importantly,
\[
 1+W/B+W\ell^6/D+\Lambda_0\ell^6/D=O(E).
 \tag{T3}\label{eq:T3}
\]

For $\beta<1/2$ the largest variable cost is $O(\ell^{90}L^{1-3\beta})$, and at $\beta=1/2$ it is $O(\ell^{91}/\sqrt L)$. Set $\mathcal G=\{K\le e^{T+W}\}$. By $\E K\le e^{2H_0}D_2$ and Lemma~\ref{counts},
\[
 \E[W_0^2\1_{\mathcal G^c}]\le e^{T-\epsilon W/2}D_2,\qquad
 \E W_0^2\le e^{T+C\ell^6J+2H_0}D_2 .
 \tag{T4}\label{eq:T4}
\]

For the first bound use $K^2\le K^{2+\epsilon}e^{-\epsilon(T+W)}$ on the exceptional event and $\ell^6J+H_0=o(\epsilon W)$. The second follows by interpolation between powers one and $2+\epsilon$.

\subsection{Evolution and the two tests}
With independent Bernoulli labels $\delta_i$ of parameter $p_0$, use masses $m_i=\delta_i Y_i/p_0$, keeping the sample fixed. Type one consists of gaps between consecutive sample points, type two of gaps between consecutive original points. For a gap $e$ of type $l$ and physical distance $d_e$ put $v_e=t_l-\tau(\log d_e)$ and use the following profile, distinct from the discrete one,
\[
 h(v)=\begin{cases}0&v\le0,\\ \min((1-v)^{-2},B)&0<v<1,\\ B&v\ge1,\end{cases}
 \qquad C(v)=\exp(-\int_0^{v_+}h),\quad w_e=a_l C(v_e),\quad b_e=h(v_e).
\]

Lay out the second lengths in original order. Immediately after each sample point having a successor insert its first length to that successor, before traversing the intervening second lengths. Keep the original gaps outside the sample extremes. Only sample points have mass. For unscaled positions $X_i$ and $z_i=X_i/R$ define
\[
 \cD(s,r)=\E\sum_{i,j} m_i m_j e^{-|z_i-z_j|},\quad
 P_j(x)=\sum_{z_i\le x}m_i e^{-j(x-z_i)},\quad
 Q_j(x)=\sum_{z_i\ge x}m_i e^{-j(z_i-x)} .
\]
Let $P=P_1$, $Q=Q_1$, $\langle\cdot\rangle=\E\int_\R\cdot\,dx$, with subscript $l$ restricting to open segments of type $l$. Write $b=b_e$ there and zero elsewhere. Direct integration gives
\[
 M=\langle P^2\rangle=\langle Q^2\rangle,\qquad
 \eta=-\partial_r\log(\cD/R)=1-\langle PQ\rangle/M
       =\langle(P-Q)^2\rangle/(2M)\in[0,1].
\]
The product from a pair is constant between its sources. Since the relative shortening speed of type two is $(1+\lambda)b-\lambda$, possibly negative at inactive gaps,
\[
 M=\mathcal D/2\ge D_2/(2p_0),\qquad
 \partial_s\log\mathcal D=\langle bPQ\rangle/M+\lambda\langle(b-1)PQ\rangle_2/M .
 \tag{T5}\label{eq:T5}
\]

These derivative formulas hold simultaneously in $r$ away from the finitely many activation times. At scaled separation $v$ the speed is at most $2Bv$ in absolute value, and $ve^{-v}\le1$ permits differentiation inside expectation. The absolute log derivative is at most $2B$ using $\langle PQ\rangle\le M$.

For $R\ge L^{100}$ put $b^0=b\1_{\{d_e\ge e^{L/2}\}}$ on segments. Omitted gaps have age at least $cT$ and length at most $e^{-cBT}$. By \eqref{four}, $H_0=o(T)$ and the first-moment bound above,
\[
 \E[K(\sum m_i)^2]\le p_0^{-2}\E K^3\le e^{CT}M .
\]

Thus integrals of squared fields on the at most $2K$ omitted segments divided by $M$, even times $B^3$, cost at most $L^{-100}$. Retain their physical lengths on the line.

Apply \eqref{cut} separately to the two types after fixing the sample. Find the nearest sample point for type one and the nearest original point for type two. Read the original fragment through that point. Use the unshifted calculation of \eqref{physical} without retention marks, with $f_0=hC$, $X=\log d_e\in[L/2,L]$ and trimming $L^{-8}$. At positive rate $h\ge1$, $|(\log h)'|\le2\sqrt B$ almost everywhere and $\sqrt B\log L/D=o(1)$. Thus the rate increases by at most a constant factor over the nonnegative increments. The relative error is $O(L^{-2/3}\log^2 L+b^0/D)=O(b^0/D)$ on this set. No derivative at age zero is needed. Choose $C_0$ large and set
\[
 d^*=b^0(1-C_0 b^0/D),\qquad b^0/2\le d^*\le b^0,
\]

Multiplying by $a_l/R$, for one-sided readings we have
\[
 \E\sum_{e\in l}\frac{w_e}R d^*_e U_eV_e
 \le \tfrac12\E\sum_{e\in l}\frac{w_e}R(U_e^2+V_e^2)
     +\frac{a_l}{2R}\E(U_{\text{end}}^2+V_{\text{start}}^2).
 \tag{T6}\label{eq:T6}
\]

Indeed one keeps adjacent pairs, and the norm integrals are at most $C(v_e)$ internally and one at the real ends. For a product restricted to $b^0\ge z>0$, use $\1_{\{h(w)\ge z\}}$ in the physical test. Then the internal norm terms can be multiplied by
$C(v_e)^{-1}\int_{v_e}^\infty h(w)C(w)\1_{\{h(w)\ge z\}}dw$.

\subsection{Reconstruction and the deficits}
Keep only segments with both endpoints in the observed fragment. Compute $\check P_j,\check Q_j$ at the reconstructed endpoints and extend them as constants on the segment. All sample sources on each side lose the same length. At a second segment at most a portion of that segment and one crossing first segment are omitted. The crossing segment may lie far to the left, but between its left endpoint and the cut there is no other sample source. At the left of a first segment only a portion of that segment is missing. These omissions shorten by $u\le2/R$ and the true field is the reconstructed one times $e^{-ju}$.

On the right of a first segment arbitrarily many second segments may be missing. Let $I$ be the full scaled interval between these sample points and $I_1$ its initial first segment. It has no interior source and the limiting right field at its right endpoint from within is $\check Q_1$. For $1\le j\le7$,
\[
 |\check Q_j-Q_j|\le 7(1-e^{-|I|})\check Q_1,\quad
 \int_I Q^2=\tfrac12(1-e^{-2|I|})\check Q_1^2,\quad
 \int_{I_1}|\check Q_j-Q_j|^2\le (98/R)\int_I Q^2 .
\]

Use $|I_1|\le1/R$ and disjointness of the intervals $I$. Altogether
\[
 \left\langle\sum_{j=1}^7(|\check P_j-P_j|^2+|\check Q_j-Q_j|^2)\right\rangle_{\text{segments}}
 \le CM/R .
 \tag{T7}\label{eq:T7}
\]

The outer endpoint readings have expected squares at most $2M$ by the exterior tails. By Cauchy--Schwarz and the reverse triangle inequality for Euclidean norms the cost in \eqref{eq:T6} of replacing readings or vector lengths by their true fields, divided by $M$, is $O(B/\sqrt R)$ in products, $O(1/\sqrt R)$ in squares and $O(1/R)$ at the ends. Bounded multipliers preserve the bounds. The total is at most $L^{-20}$.

Write $\Gamma_l(U)=\langle d^*PQU\rangle_l/M$, $N_l=\langle P^2+Q^2\rangle_l/(2M)$ and
\[
 \Delta_l=N_l-\Gamma_l(1)+L^{-12},\quad
 \Gamma=\Gamma_1+\Gamma_2,\quad
 \Delta=1-\Gamma(1)+2L^{-12}.
\]

Testing $\check P_1,\check Q_1$ gives $\Delta_l\ge L^{-12}-L^{-20}$. Also $\Delta-\Delta_1-\Delta_2=1-N_1-N_2$ is the exterior square contribution. For left-readable segmentwise constant $0\le U\le1$ test $(1\pm U)\check P_1,\check Q_1$. Use $(1+U)^2\le1+3U$, $(1-U)^2\le1-U$ to get
\[
 \Gamma(U)\le C\Delta+C\langle P^2U\rangle/M,\qquad
 \langle P^2U\rangle/M\le C\Delta+2\Gamma(U).
 \tag{T8}\label{eq:T8}
\]

The exterior extension in $[0,1]$ is arbitrary. Reflect for right readings. For $R\ge7L^{100}$ test the lengths of $(\check P_1,\check P_j)$ and $(\check Q_1,\check Q_j)$, replace by the true fields and subtract the scalar product. Rationalizing as in \eqref{angle} bounds $\Gamma((P_j/P-Q_j/Q)^2)/4$ by
\[
 \Delta(r)+\frac{M(r-\log j)}{jM(r)}\Delta(r-\log j)
\]

The factor $1/j$ comes from the coordinate $jx$ at $R/j$. The coefficient is at most one and $d^*$ is radius independent.

\subsection{The continuous radius estimate}
Extend $\Delta=2$ below $r=100\ell$ and use the true energy and $\eta$ everywhere. We show at $r_*=A\ell$
\begin{equation}\label{jointrad}
 \wt\eta(r_*)\le C\ell^2\wt\Delta(r_*)+O(L^{-4}).
\end{equation}
Here are the details of the continuous version of Section~\ref{radius}. Use the same $f(v)=\1_{\{v\ge0\}}e^{-v}(1-e^{-v})^6$ and set $F(x)=\sum m_i f(x-z_i)$, $G(x)=\sum m_i f(z_i-x)$, $\cH=\langle|F''|^2\rangle/M$. At $x$ use $B_-,B_+$ defined by suprema of the first three absolute derivatives summed on $[x-1,x]$ for $F$ and $[x,x+1]$ for $G$. Set $w_-=|FF''-(F')^2|/P^2$, $w_+=|GG''-(G')^2|/Q^2$, with zero ratios at zero. Then for intervals $I$ of a partition of mesh $a_0\le1$,
\[
 \sum_{j=1}^7\langle(P_j-P/j)^2+(Q_j-Q/j)^2\rangle+
 \sum_{j=1}^4\langle |F^{(j)}|^2+|G^{(j)}|^2\rangle\le CM\eta,\qquad
 \E\sum_I[(B_I^-)^2+(B_I^+)^2]\le CM\eta/a_0.
\]
Indeed the multiplier of $P_j-P/j$ is $1/(j+i\xi)-1/(j(1+i\xi))$, bounded by a constant times $2|\xi|/(1+\xi^2)$, the modulus for $P-Q$. Use the exponential expansion and the derivative cancellations in \eqref{square}, then the enlarged-interval Sobolev argument for \eqref{sup}. For radius multiplied by $A'$ the difference multiplier in the original coordinates has modulus $2|\xi|/((A')^{-2}+\xi^2)$. Split at $e^{\pm H}$ for fixed large $H$. As in \eqref{freq} the middle annulus is bounded by $C_H|\xi|^2|\widehat f(\xi)|$. The low and high multipliers are at most $2e^{-2H}$ and two times those at $A'=e^H,e^{-H}$ respectively. Squared norms at $A'$ in current coordinates carry a factor $A'$, and $M(r+H)\le e^H M(r)$, $M(r-H)\le M(r)$ by $0\le\eta\le1$. Thus normalized tail costs are at most $Ce^{-H}$ times the shifted $\eta$. Convolving and absorbing yields $\wt\eta\le C\wt{\cH}$.

The integration by parts in \eqref{regular} at $b'=0$ gives
\[
 \cH\le C\alpha_0^{4/3}\eta+C\alpha_0^{-2}
    \langle P^2 w_-^2\1_{\{F\ge2\alpha_0P>0\}}\rangle/M .
\]
Indeed where $F<2\alpha_0 P$, $\langle P^2\1_{\{F<2\alpha_0P\}}\rangle\le CM\eta$ by the bound on $F-P/7$. Use $|F''|+|F''-(F')^2/F|\le CF^{2/3}P^{1/3}$ there. On the complement use $P/F\le1/(2\alpha_0)$.

For a shortening $u\le1$ the normalized smooth readings $F/P,w_-,B_-/P$ (and their reflections) change by $O(u)$. Align the unit windows at the observation point and differentiate source by source using $|f^{(j)}(v)|\le Ce^{-v}\1_{\{v\ge0\}}$ for $0\le j\le4$. The suprema can be taken over a countable dense set. On the right of a first segment with $|I|\le R^{-1/2}$ this suffices. Otherwise the supremum of either squared field in $I$ is $2/(1-e^{-2|I|})$ times its integral. Hence $I_1$ costs only a fraction $C/\sqrt R$, with total $\Gamma$ cost $CB/\sqrt R$. Apply \eqref{eq:T8} to the reconstructed squared derivative ratios after division by a constant. The angle estimate and these bounds give for $e=\max_{1\le j\le7}|P_j/P-Q_j/Q|$
\[
 \Gamma(e^2)\le C\Delta_*,\qquad
 \Gamma((B_-/P)^2+(B_+/Q)^2)\le C(\Delta+\eta),\qquad
 \Delta_*=\sum_{j=1}^7\Delta(r-\log j).
\]

\lead{Transfer through an earlier interval}
For $m_0=\theta a_0/\ell$, $A_0=\omega a_0$ with small fixed $\theta,\omega$, use $V=\int_{x-m_0}^x b^0$ and $W'=\int_{x-a_0}^{x-m_0}b^0$. On $\{F\ge\alpha_0P>0,\ V\le2(A_0+W')\}$ we have
\[
 \Gamma(w_-^2\1_{\{F\ge\alpha_0P>0,\ V\le2(A_0+W')\}})
 \le C_{\alpha_0}\{m_0^{-2}\Delta_*+(a_0^2+\omega)(\Delta+\eta)\}.
\]
To verify this use \eqref{twocut} at positions $y<x$ with $v=x-y\in[m_0,a_0]$. Its proof uses only the expansions at the two endpoints and the derivative bounds, which hold here with $P(x),Q(y)$ as denominators. For a dyadic level $\tau\le w_-<2\tau$ keep good positions of positive $d^*PQ$ where $e/m_0+a_0(B_-/P+B_+/Q)<c_{\alpha_0}\tau$. The remainder is covered by the last two bounds. For every earlier $y$ in the window with $b^0(y)>0$, $P(y)\ge F(y)\ge c_{\alpha_0}P(x)$ and $Q(y)\ge e^{-a_0}Q(x)$. Thus $e(y)/m_0+a_0 B_+(y)/Q(y)\ge2c_{\alpha_0}\tau$. In an interval of length $a_0$ good positions of this level are less than $m_0$ apart. Let $x_*$ be their supremum. By continuity of the sliding integrals their total $b^0$ integral is at most $2(A_0+W'(x_*))$. Approach $x_*$ from good positions to obtain the earlier-window inequalities at every interior $y$, without requiring any field value at $x_*$. The comparison of $P,Q$ across good levels in \eqref{charge} applies unchanged by regularity and the small angle at the earlier position. Each $y$ serves at most two partition intervals per level. The eligible squared levels sum geometrically to at most $C_{\alpha_0}(e(y)/m_0+a_0 B_+(y)/Q(y))^2$. This bounds the $W'$ term since $d^*\asymp b^0$. At the highest occupied level $\tau P\le CB_-$ and $\tau Q\le CB_+$ since $|w_--w_+|\le Ce$. Hence the $A_0$ term costs at most $C_{\alpha_0}A_0 B_I^-B_I^+$ per interval before normalization, giving $C_{\alpha_0}\omega\eta$ after summation.

Reconstruct the two windows from the left history. Omitted length is at most $2/R$ even if a crossing segment lies far to the left. Each retained piece keeps its order and rate. Only the deleted pieces and the two endpoint strips matter, so $|\check V-V|+|\check W'-W'|\le CB/R$. Use in the second bound of \eqref{eq:T8} the readable quantity
\[
 C^{-1}\check w_-^2\1_{\{\check F\ge(3\alpha_0/2)\check P>0\}}
                  \1_{\{\check V\le(3/2)(A_0+\check W')\}} .
\]
By the margins and $B/R=o(A_0)$ this covers the smaller regular set with $V\le A_0+W'$ and is supported on the larger set just estimated. Smooth reading errors are covered by the reserved deficit. On an interval starting at $j$, put $J_j(x)=A_0+\int_j^x b^0$. After the first $m_0$ units, $V>A_0+W'$ implies $J_j(x)>2J_j(x-m_0)$. Integrating the difference of logarithms gives exceptional length at most $m_0[1+\log_2(1+B/\omega)]$. Since $Pw_-\le CB_-$ this costs $C_\omega\theta\eta$. First take $\alpha_0$ small, then $a_0,\omega$ small and finally $\theta$ small, to obtain $\cH\le\zeta\eta+C_\zeta\ell^2\Delta_*$ for arbitrary fixed $\zeta>0$. Convolve at $A\ell$. The mass below $\log(7L^{100})$ is $O(L^{-10})$ and $\cH\le C$ globally. Absorption by the frequency comparison proves \eqref{jointrad}.

\subsection{Paying for the extra speed}
Set $G(z)=\Gamma(\1_{\{b^0\ge z\}})$. For $4\le z\le B$ the first height at rate $z$ is $\sqrt z-1$, so from below $z/4$ it costs at least $\sqrt z/2$ in height. Use the threshold version of \eqref{eq:T6}, pay for omitted segments separately and on $b^0\ge z/4$ use $d^*\ge z/8$ and $P^2+Q^2=2PQ+(P-Q)^2$. Thus
\[
 G(z)\le C e^{-\sqrt z/2}+(C/z)G(z/4)+C\eta+C L^{-12}.
\]

Iterating twice from $G\le2$ gives $G(z)\le C((1+z)^{-2}+\eta+L^{-12})$, hence
\[
 M^{-1}\langle(b^0)^2PQ\rangle\le2\int_0^B G(z)\,dz\le C(1+B\eta).
\]

Replacing $b$ by $d^*$ in \eqref{eq:T5} costs $C(1+B\eta)/D$. Use the second type separately,
\[
 \Gamma_2(1)-\langle PQ\rangle_2/M
 =\langle(P-Q)^2\rangle_2/(2M)+L^{-12}-\Delta_2
 \le\eta+L^{-12}.
\]

This avoids a constant error multiplied by $\lambda$. Thus
\[
 \partial_s\log\mathcal D\le1-\Delta+C/D+C(\lambda+\ell^{-10})\eta .
 \tag{T9}\label{eq:T9}
\]

Convolve at $r_*=A\ell$. Below $\log(7L^{100})$ use the crude derivative bound $2B$ and bounded extended deficit for a cost $O(L^{-5})$. By \eqref{jointrad}, $\ell^2(\lambda+\ell^{-10})=o(1)$ gives $\partial_s\widetilde{\log\cD}\le1+C/D$. The true log energy is one-Lipschitz in $r$ on the whole line. Integrating over at most $W$ time units and removing the convolution gives
\[
 \mathcal D(s_1,r_*)\le C\exp\{s_1-s_0+C W/D\}\mathcal D(s_0,r_*).
 \tag{T10}\label{eq:T10}
\]

We retain $W/D$ since it can grow for $\beta\le1/3$.

\section{Returning to the original pairs}\label{join}

\subsection{The initial comparison}
Partition the sites into deterministic cells of length $b_0=\lfloor e^{x(s_0)}\rfloor$ and temporarily number cells containing sample points. The first survival function $c_0(d)=C(s_0-\tau(\log d))$ satisfies $c_0(d)\ge c\min(1,d/b_0)$. For $\log d\ge L/2$ integrate the log slope $O(B/D)<1$. Otherwise use $c_0(d)\ge e^{-BT}$ with $BT=O(L/\ell^{10})$ and $d/b_0\le e^{-L/3}$. Every two occupied cell steps thus cost at least a fixed positive first length. For cell $I$ let
\[
 E_I=\sum_{i,j\in I}m_i m_j
 \exp\left(-R_*^{-1}e^{-2\Lambda_0}
      \sum_{\substack{e\text{ of type two}\\\text{between }i,j}}c_0(d_e)\right).
\]
The within-cell contribution is at most $E_I$. Across cells keep the second lengths inside the two cells to their facing sample endpoints and the first lengths in between. The square of each one-sided sum to its endpoint is at most $E_I$ by the triangle inequality. Thus the ordered cross contribution is at most $Ce^{-c|I-I'|/R_*}\sqrt{E_I E_{I'}}$ in terms of occupied indices. Row sums give $\cD(s_0,r_*)\le CR_*\,\E\sum_I E_I$. Restore empty cells. The second lengths inside deterministic cells are independent of the sample labels, so off-diagonal sampling probabilities cancel and the full expected diagonal equals $p_0^{-1}D_2$.

A bar now denotes the shifted discrete rule. Take $\tau_0=2+C_0\ell^6(\Lambda_0+A\ell)/D$. Since $x(s_0+\tau_0)\sim L$ we have $\bar B\ge cD/\ell^6$. Within a cell every original gap has $v=s_0-\tau(\log d)\ge0$ and tangency occurs before one. Thus at every common perturbation
\[
 \bar c_{s_0+\tau_0}(d)
 \le e^{-cD(v+\tau_0-1)/\ell^6}+\delta_0
 \le R_*^{-1}e^{-2\Lambda_0} C(v)+\delta_0,\quad
 \delta_0=e^{-x(s_0+\tau_0)^\nu}.
\]

Use $C(v)\ge e^{-Bv}$ and $D/\ell^6\gg B$, taking $C_0$ large. Put $z_e=R_*^{-1}e^{-2\Lambda_0}C(v)$. By convexity $e^{-z_e}\le1-(1-e^{-1})z_e$, at most the discrete mean factor at radius one plus $\delta_0$. Products of factors in $[0,1]$ have positive difference at most the sum of positive factor differences. Compare first at fixed perturbation, use independent retention to multiply, then average the perturbation. Intervening original gaps within a cell are unchanged from the full vector. The total error is at most $\delta_0\E K W_0^2=o(D_2)$ by \eqref{bandrough}, $\nu>1-\beta$ and $H_0=o(L^{1-\beta})$. Use \eqref{single} since $H_0=o(L^{\nu_2})$, together with $p_0^{-1}\le e^{s_0}$, $dP_a(x(t))/dt=1+O(D^{-1})$ on this interval and \eqref{eq:T3}. We obtain
\[
 \mathcal D(s_0,r_*)\le R_*\exp\{P_a(x(s_0))+C E\}D_2 .
 \tag{T11}\label{eq:T11}
\]

\subsection{The terminal comparison}
At $s_1$ the second clock equals $T+3+10T/B$. Every second segment has length at most $e^{-10T}$. On $\mathcal G$ their total length is at most $e^{-8T}$ and removing them increases each weight by a factor at most $\exp(e^{-8T}/R_*)$. On the complement use the full conditional moment
\[
 \E[(\sum m_i)^2\mid Y]=W_0^2+(p_0^{-1}-1)\sum Y_i^2 .
\]

By \eqref{eq:T4} the exceptional contribution is at most $(e^{T-\epsilon W/2}+e^{T-2W})D_2=o(e^{s_1}D_2)$. By \eqref{eq:T10}, \eqref{eq:T11}, \eqref{eq:T3} and $P_a(x(s_1))-P_a(x(s_0))\ge s_1-s_0$, the energy with only first segments satisfies
\[
 R_*^{-1}\mathcal D_1(s_1,r_*)\le e^{P_a(x(s_1))+C E}D_2 .
 \tag{T12}\label{eq:T12}
\]

Take $q_0=2+6W/B$. For a first gap put $v=s_1-\tau(\log d)$. If $v\le q_0$ then the discrete rule at $s_1-q_0$ retains it surely and $e^{-1/R_*}\le e^{-C(v)/R_*}$. Otherwise $C(v)\le e^{-6W}$, so even the factor one exceeds the continuous factor by at most $e^{-6W}/R_*$. To sum these errors count sampled gaps. For distinct $i,j$ with $Y_iY_j>0$ and bounded weight $H$,
\[
 \E[m_i m_j H\mid Y]
   =Y_iY_j\,\E[H\mid Y,\delta_i=\delta_j=1].
 \tag{T13}\label{eq:T13}
\]

All other marks are still independent. On $\mathcal G$ the conditional mean number of sampled points is at most $2+p_0(K-2)\le2+e^{3W}$. By \eqref{eq:T4} the total excess is at most $R_*^{-1}e^{T-2W}D_2$ for large $N$. Diagonals are unchanged and the exceptional event can be paid for as before. Thus \eqref{eq:T12} bounds $R_*^{-1}\overline{\cD}^{\mathrm sam}(s_1-q_0,r_*)$ as well.

Take $\tau_1=2+C_1 W\ell^6/D$. The interval from $s_1-q_0$ to $T+\tau_1$ has length at least $\ell^5$ and lies at $T+o(T)$. Apply \eqref{relative} to the full sampled vector. Fixing the sample is a zero-preserving transformation and the common mass normalization cancels, with the same level span at both endpoints. No cut is tested conditional on $\mathcal G$. Since $q_0+\tau_1=O(E)$ by \eqref{eq:T3},
\[
 \overline{\mathcal D}^{\text{sam}}(T+\tau_1,0)\le e^{P_a(L)+C E}D_2 .
\]

Now each sampled gap is retained with probability at most $2e^{-5W}$ by $\bar B\ge cD/\ell^6$, the floor bound and large $C_1$. For every distinct original pair on $\mathcal G$ apply \eqref{eq:T13} again. The conditional probability that some intervening gap is retained is at most $2e^{-5W}(2+e^{3W})=o(1)$. A fully merged pair has weight one and the sampled diagonal only increases in expectation. Hence the left side is at least $(1-o(1))\E[W_0^2\1_{\mathcal G}]$. Add \eqref{eq:T4} to prove \eqref{eq:T1} in the assumed amplitude range.

\subsection{All amplitudes}
Average integer shifts of bands of $\lfloor H_0/2\rfloor$ dyadic levels. Each band can be rescaled into $[e^{-H_0},1]$ on its positive support. Differences at most $H_0/8$ are covered with a fixed positive probability. For a more distant pair of levels $i>j$, put $p=2+\epsilon$, $p'=p/(p-1)$ and apply H\"older with $p'$ on the upper level. Interpolate Lemma~\ref{counts} between one and $p$ to obtain
\[
 2^{i+j}\E K_i K_j\le
   e^{T+C\ell^6J}2^{-\epsilon(i-j)/p}e_i^{1/p'}e_j^{1/p}.
\]

At fixed difference the level factors sum to at most $\sum e_i\le D_2$. The geometric tail costs $O(\epsilon^{-1})$, absorbed along with $C\ell^6 J$ by the decay from $\epsilon H_0=\ell^{10}J$. This proves \eqref{eq:T1} and completes Lemma~\ref{growth}.

\section*{Statement on AI use}
The author supplied research notes and earlier manuscript material. OpenAI tools, including Codex, assisted in developing and checking the renewal, compensation, stability and blocking arguments and in drafting and revising the English text and LaTeX source. The appendix adapts material from the author's earlier preprint \cite{zhang}. The endpoint results and extensions here are not claimed to have been formally verified.

\end{document}